\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,longtable,array,enumitem}
\usepackage{xcolor,xurl,hyperref,tikz,caption,placeins}
\usetikzlibrary{arrows.meta,calc,positioning,patterns,decorations.pathreplacing}
\definecolor{PBblue}{HTML}{245B91}
\definecolor{PBteal}{HTML}{217A69}
\definecolor{PBorange}{HTML}{CE7927}
\definecolor{PBviolet}{HTML}{7B52A1}
\definecolor{PBred}{HTML}{B64750}
\definecolor{PBgray}{HTML}{657483}
\tikzset{PB weight basis/.style={x={(.5cm,.866025404cm)},y={(-.5cm,.866025404cm)}},
  PB grid/.style={draw=PBgray!20,line width=.25pt},
  PB wall/.style={draw=PBgray!70,line width=.7pt},
  PB label/.style={font=\small,fill=white,inner sep=1.5pt},
  >=Stealth,line join=round}

\definecolor{linkblue}{RGB}{29,65,105}
\hypersetup{colorlinks=true,allcolors=linkblue,pdftitle={Paper Boats in Affine Weyl Groups},pdfauthor={Henry Shing and Xun Xie}}
\setlist{topsep=4pt,itemsep=3pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\PB}{\operatorname{PB}}

\newcommand{\conv}{\operatorname{conv}}

\title{Paper Boats in Affine Weyl Groups:\\Tiling, Chamber Translations,\\and Geometric Counting}
\author{Henry Shing \qquad Xun Xie\\[0.35em]\small Beijing Institute of Technology}
\date{27 October 2026}
\begin{document}
\maketitle
\begin{abstract}
Paper boats are the pieces obtained by removing smaller dominant
Bruhat intervals from a fixed family in the lowest two-sided cell of
an affine Weyl group. We study these pieces for arbitrary reduced
crystallographic root systems and for both fundamental factors.
A quantum Bruhat criterion gives an intersection formula, a tiling
of the affine Weyl group, and an explicit rule for assigning an
element to its boat. Every interval admits saturated lattice slices
whose polytopes deform within the Coxeter fan. We use these slices
to partition each boat into Levi-face differences and prove that,
when each Dynkin coordinate remains in the same one of the ranges
$\{0\}$, $\{1\}$, and $\{2,3,\ldots\}$, its section in each fixed
Weyl chamber changes by a specified translation. In the interior,
the alcoves have a $W\times W$ parametrization and the boat has
$|W|^2$ elements. Finally, toric Riemann--Roch expresses the entire
interval counting polynomial uniquely as a fixed linear combination
of the volumes of the prescribed parabolic faces of the Weyl
polytope. The statements include wall parameters, all coweight
cosets, and fixed length-zero conjugations. Proofs are mathematical;
exact computations are recorded separately as consistency checks.
\end{abstract}
\clearpage
\tableofcontents
\clearpage
\section{Introduction}\label{sec:introduction}

The cardinality of a Bruhat interval is an elementary question whose
answer reflects several kinds of structure: Coxeter order, the geometry
of Weyl polytopes, and lattice-point enumeration. For families in the
lowest two-sided cell of an affine Weyl group, the paper boats of
Castillo, de la Fuente, Libedinsky, and Plaza~\cite{boat} provide a way
to separate a growing interval into finite pieces. Their work establishes
the dominant type-$A$ theory and formulates extensions to other root
systems and to the full lowest-cell families. The present article
develops these extensions through a common geometric description of
the relevant intervals.

There are two related objects throughout the paper. A \emph{Bruhat
interval} grows with its dominant parameter; a \emph{paper boat} is
the part of that interval left after removing all intervals with
strictly smaller parameters in the same coroot-lattice coset. The
interval has a polynomial counting function. The boat instead has a
shape that is constant, up to chamberwise translations, on a finite
partition of parameter space. The lattice-slice theorem connects
these two behaviours.

\subsection{Families and principal results}

Let $\Phi$ be a reduced crystallographic root system of rank $n$,
with finite Weyl group $W$, longest element $w_0$, coroot lattice
$Q^\vee$, and coweight lattice $P^\vee$. We use the negative
fundamental alcove $A^-$ and the associated affine Weyl group
$W_{\mathrm{aff}}=Q^\vee\rtimes W$. Write
\[
 \lambda=\sum_{i=1}^n m_i\omega_i^\vee,\qquad m_i\in\mathbb Z_{\ge0}.
\]
The finite set $\mathcal F$ consists of the elements whose alcoves
lie in the negative fundamental coweight parallelotope. Fix
$A,b\in\mathcal F$. The length-zero element $\sigma_\lambda$ is
chosen so that $t_\lambda\sigma_\lambda^{-1}\in W_{\mathrm{aff}}$.
The interval and its boat are
\[
 J_{A,b}(\lambda)=[e,A^{-1}t_\lambda w_0b\sigma_\lambda^{-1}],
 \qquad
 \PB_{A,b}(\lambda)=J_{A,b}(\lambda)
 \setminus\bigcup_{\substack{\mu<\lambda\\\lambda-\mu\in Q^\vee}}
 J_{A,b}(\mu).
\]
All inequalities between dominant parameters refer to dominance in
the simple-coroot basis. Section~\ref{fnd:conventions} specifies
the conventions in full, including length-zero conjugation.

The results have three main parts.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textbf{Intersection and tiling.}
Within a fixed coweight coset, two intervals intersect in the interval
at the coordinatewise meet of their dominant parameters. Their boats
therefore form a disjoint tiling. A terminating dominant-closure
procedure computes the unique parameter, in that coset, of the boat
containing a given element. These assertions hold for every fundamental factor pair
and every reduced crystallographic root system
(Section~\ref{fnd:conventions}).

\item \textbf{Chamberwise translation.}
Call two dominant parameters $\lambda$ and $\mu$ \emph{in the same
zone} if $\min(m_i,2)=\min(m_i',2)$ for every $i$.
For $h\in W$, let $\mathcal P_{A,b,\tau}(\lambda;h)$ denote the
set of open alcoves of the boat, after a fixed length-zero
conjugation $\tau$, that lie in the physical chamber $hC^+$.
Then
\begin{equation}\label{intro:chamber}
 \mathcal P_{A,b,\tau}(\mu;h)
 =h(\mu-\lambda)+\mathcal P_{A,b,\tau}(\lambda;h).
\end{equation}
In particular, boat cardinality is constant on each zone. If every
$m_i\ge2$, the boat has an explicit $W\times W$ parametrization
and cardinality $|W|^2$. The proof first constructs Levi blocks and
then locates them relative to the root hyperplanes through the origin
(Sections~\ref{sec:levi-blocks} and~\ref{sec:chamber-translations}).

\item \textbf{Geometric counting.}
For $J\subseteq\{1,\ldots,n\}$, put
\[
 F_J(\lambda)=\conv(W_J\lambda),\qquad
 L_J=\sum_{j\in J}\mathbb Z\alpha_j^\vee,\qquad
 U_J(\lambda)=\operatorname{Vol}_{L_J}F_J(\lambda).
\]
Here volume means ordinary Euclidean volume divided by the covolume
of the direction lattice, with no factorial; $U_\varnothing=1$.
There are unique rational constants $\nu_{J,A,b}$ such that
\begin{equation}\label{intro:volume}
 |J_{A,b}(\lambda)|
 =\sum_{J\subseteq\{1,\ldots,n\}}\nu_{J,A,b}U_J(\lambda)
 \quad\text{for every }m_i\ge0.
\end{equation}
This is one polynomial of total degree $n$, valid on every wall and
across all coweight cosets. Its top-degree term is
$|W|\operatorname{Vol}_{Q^\vee}\conv(W\lambda)$.
The faces in~\eqref{intro:volume} are the prescribed faces of the
original Weyl polytope, so the formula accounts for every lower-degree
term as well (Sections~\ref{sec:lattice-slices}
and~\ref{sec:geometric-counting}).
\end{enumerate}

\subsection{Proof strategy and relation to the literature}

The order-theoretic starting point is Schremmer's quantum Bruhat
criterion~\cite{schremmer}. The upper endpoints in our families have
a unique length-positive direction. This converts interval membership
into lower bounds on the dominant parameter, from which the meet
identity and the closure algorithm follow. We explicitly transport
between positive and negative fundamental alcoves before applying the
criterion; the convention issue is discussed in
Schremmer's note~\cite{schremmer-conventions}.

For the geometric arguments we write an element as
$qt_\nu\sigma_\lambda^{-1}$ and fix its finite part $q$.
The resulting translation labels form precisely the lattice points of
\[
 \Pi_\lambda+R_b-q^{-1}R_A,
 \qquad \Pi_\lambda=\conv(W\lambda),
\]
in the coset $\lambda+Q^\vee$. The finite polytopes $R_a$ depend only
on the fundamental factors. A root-edge theorem for Bruhat interval
polytopes~\cite{barkley} places their normal fans under the Coxeter
fan. This single fan is the geometric input shared by the shape and
counting arguments.

On the shape side, inclusion--exclusion over lower covers cancels
the tangent directions corresponding to large Dynkin coordinates.
Brion's theorem~\cite{brion} identifies the surviving terms with
exposed Levi faces. An extremal-root estimate then shows that the
translations of these faces agree within each physical Weyl chamber,
giving~\eqref{intro:chamber}. On the counting side, multivariate
Ehrhart theory first produces a global polynomial. Toric
Riemann--Roch on the smooth Coxeter-fan variety then expresses it
in the face volumes in~\eqref{intro:volume}. A squarefree coefficient
argument proves uniqueness and extracts the constants.

In the numbering of \emph{Paper BOAT}, version~3~\cite{boat}, the
intersection and tiling statements extend Lemma~3.7 and Theorem~3.8
to the full families of Conjecture~2.12. The chamber translation
statement extends the shape conclusion of Theorem~3.13.
Formula~\eqref{intro:volume} gives the prescribed geometric expression
of Conjecture~4.10 and contains Conjecture~1.3 as a special case.
Theorem~4.8 of that paper supplies the earlier dominant type-$A_3$
result. These comparisons concern the precise basic-factor families
defined above.

All main arguments are proofs over arbitrary root systems. The
finite computations in Appendix~\ref{app:verification} serve to
check conventions, formulas, and implementations; no general theorem
is inferred from a finite rank search. We do not address the optimality
of the zone partition in this article.

\section{Bruhat intervals, intersections, and tilings}
\label{fnd:conventions}

Let $\Phi$ be a reduced crystallographic root system of rank $n$, with
positive system $\Phi^+$, simple roots $\alpha_1,\ldots,\alpha_n$, and
finite Weyl group $W$. We write $w_0$ for its longest element, $Q^\vee$
for the coroot lattice, and $P^\vee$ for the coweight lattice. All
constructions take place in $V=Q^\vee\otimes_{\mathbb Z}\mathbb R$.
Our convention for the affine and extended affine Weyl groups is
\[
 W_{\mathrm{aff}}=Q^\vee\rtimes W,
 \qquad \widetilde W=P^\vee\rtimes W,
 \qquad (t_\nu u)(p)=\nu+u(p).
\]
Thus translations in this notation are on the left. Put
\[
 C^+=\{p\in V:\langle p,\alpha_i\rangle\geq0\ (1\leq i\leq n)\},
 \qquad (P^\vee)^+=P^\vee\cap C^+.
\]
The base alcove, and therefore the Bruhat order throughout the paper,
are determined by
\begin{equation}\label{fnd:negative-alcove}
 A^-=\{p\in V:-1<\langle p,\alpha\rangle<0
                    \text{ for every }\alpha\in\Phi^+\}.
\end{equation}
The affine Weyl group acts simply transitively on the alcoves. We call
$x\in W_{\mathrm{aff}}$ dominant if $xA^-\subset C^+$, and denote the
set of such elements by $W_{\mathrm{aff}}^+$. Alcoves are open, so an
alcove whose closure meets a chamber wall requires no special convention.

The dominance order on $P^\vee$ is the integral order
\begin{equation}\label{fnd:dominance}
 \xi\leq_{\mathrm{dom}}\eta
 \quad\Longleftrightarrow\quad
 \eta-\xi\in\sum_{i=1}^n\mathbb Z_{\geq0}\alpha_i^\vee.
\end{equation}
In particular, distinct cosets of $Q^\vee$ are incomparable. A cover
$\eta\lessdot\lambda$ will always mean a cover in the subposet
$(P^\vee)^+$ with this order, rather than in the full coweight lattice.

The basic negative alcoves are indexed by the finite set
\begin{equation}\label{fnd:basic-factors}
 \Pi^-=\{p\in V:-1\leq\langle p,\alpha_i\rangle\leq0
                          \ (1\leq i\leq n)\},
 \qquad
 \mathcal F=\{a\in W_{\mathrm{aff}}:aA^-\subset\Pi^-\}.
\end{equation}
For $b\in\mathcal F$ and $\lambda\in(P^\vee)^+$, define
$\theta_b(\lambda)$ geometrically by
\begin{equation}\label{fnd:theta-geometric}
 \theta_b(\lambda)A^-=\lambda+w_0bA^-.
\end{equation}
The right side is an alcove in $C^+$, so this specifies a unique
element of $W_{\mathrm{aff}}^+$.

To give its algebraic expression, let
$\Omega=\{\tau\in\widetilde W:\tau A^-=A^-\}$.
The natural map $\Omega\longrightarrow P^\vee/Q^\vee$ is an
isomorphism, sending $\tau$ to $\tau(0)+Q^\vee$. In this paper
$\sigma_\lambda$ denotes the unique element satisfying
\begin{equation}\label{fnd:sigma-convention}
 \sigma_\lambda(0)\equiv\lambda\pmod{Q^\vee},
 \qquad\text{equivalently}\qquad
 t_\lambda\sigma_\lambda^{-1}\in W_{\mathrm{aff}}.
\end{equation}
This indexes $\Omega$ by $\tau(0)$; hence $\sigma_\lambda$ is the
inverse of the representative indexed by $\lambda$ through
$-\tau(0)$ in \cite[Equation~(2.5)]{boat}. With our convention one has
\begin{equation}\label{fnd:theta-algebraic}
 \theta_b(\lambda)=t_\lambda w_0b\sigma_\lambda^{-1}.
\end{equation}
Indeed, this product belongs to $W_{\mathrm{aff}}$ and has the alcove
in \eqref{fnd:theta-geometric}, since $\sigma_\lambda^{-1}$ fixes $A^-$.
The geometric definition is independent of any notation for $\Omega$.

\begin{definition}\label{fnd:endpoints}
For $A,b\in\mathcal F$ and $\lambda\in(P^\vee)^+$, set
\[
 Y_{A,b}(\lambda)=A^{-1}\theta_b(\lambda),
 \qquad J_{A,b}(\lambda)=[e,Y_{A,b}(\lambda)].
\]
The associated paper boat is
\begin{equation}\label{fnd:boat-definition}
 \operatorname{PB}_{A,b}(\lambda)
 =J_{A,b}(\lambda)\setminus
       \bigcup_{\eta\lessdot\lambda}J_{A,b}(\eta).
\end{equation}
For an outer parameter $\tau\in\Omega$, define
\[
 Y_{A,b}^{\tau}(\lambda)=\tau Y_{A,b}(\lambda)\tau^{-1},
 \quad J_{A,b}^{\tau}(\lambda)=[e,Y_{A,b}^{\tau}(\lambda)],
 \quad
 \operatorname{PB}_{A,b}^{\tau}(\lambda)
 =\tau\operatorname{PB}_{A,b}(\lambda)\tau^{-1}.
\]
\end{definition}

These endpoints are those of the lowest two-sided cell parametrization
in \cite[Equation~(2.24)]{boat}, and
\eqref{fnd:boat-definition} is its boat construction. We include both
basic factors throughout. The outer parameter acts by conjugation;
it is distinct from the parameter-dependent correction
$\sigma_\lambda$ in \eqref{fnd:theta-algebraic}. Since $\Omega$
permutes the walls of $A^-$, its conjugation action permutes the affine
simple reflections. It therefore preserves Bruhat order, and
$J_{A,b}^{\tau}(\lambda)=\tau J_{A,b}(\lambda)\tau^{-1}$.
It will suffice to prove the assertions below with $\tau=e$.

Figure~\ref{fig:alcove-setup} fixes the geometry in type $A_2$.
Throughout the planar figures, $(u,v)$ denotes
$u\omega_1^\vee+v\omega_2^\vee$; the coweight directions meet at
$60^\circ$. Triangles are drawn with their edges for visibility,
although the alcoves themselves are open. The figures follow the
alcove-based presentation of \cite[Figures~1--2]{boat} and use the
conventions of this paper.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={font=\small}]
\begin{scope}[shift={(3.1cm,3.2cm)},PB weight basis,scale=1.45]
  \path[fill=PBteal!5] (0,0)--(1.6,0)--(1.6,1.6)--(0,1.6)--cycle;
  \draw[PB wall,->] (0,0)--(1.75,0) node[below right] {$\omega_1^\vee$};
  \draw[PB wall,->] (0,0)--(0,1.75) node[below left] {$\omega_2^\vee$};
  \node[PBteal] at(.95,.95) {$C^+$};
  \path[fill=PBblue!22,draw=PBblue,line width=1pt] (0,0)--(-1,0)--(0,-1)--cycle;
  \path[fill=PBorange!23,draw=PBorange,line width=1pt] (-1,-1)--(-1,0)--(0,-1)--cycle;
  \draw[PBgray,line width=1pt] (0,0)--(-1,0)--(-1,-1)--(0,-1)--cycle;
  \node at(-.3,-.3) {$A^-$};
  \node at(-.73,-.73) {$s_0A^-$};
  \node[left] at(-1,0) {$-\omega_1^\vee$};
  \node[right] at(0,-1) {$-\omega_2^\vee$};
  \node[below] at(-1,-1) {$\Pi^-$};
  \fill[PBgray] (0,0) circle (1.1pt);
  \node[above right,inner sep=1pt] at(0,0) {$0$};
\end{scope}
\begin{scope}[shift={(10.3cm,.55cm)},PB weight basis,scale=.93]
  \begin{scope}
    \clip (-.2,-.2)--(4.15,-.2)--(4.15,4.15)--(-.2,4.15)--cycle;
    \foreach \k in {0,...,8}{
      \draw[PB grid] (\k,0)--(\k,5);
      \draw[PB grid] (0,\k)--(5,\k);
      \draw[PB grid] (0,\k)--(\k,0);
    }
  \end{scope}
  \draw[PB wall,->] (0,0)--(4.2,0) node[right] {$\omega_1^\vee$};
  \draw[PB wall,->] (0,0)--(0,4.2) node[left] {$\omega_2^\vee$};
  \path[fill=PBblue!22,draw=PBblue,line width=1.1pt] (2,2)--(3,2)--(2,3)--cycle;
  \path[fill=PBorange!23,draw=PBorange,line width=1.1pt] (3,3)--(3,2)--(2,3)--cycle;
  \draw[PBgray,line width=1pt] (2,2)--(3,2)--(3,3)--(2,3)--cycle;
  \draw[->,PBteal,line width=1pt] (0,0)--(1.95,1.95);
  \node[PB label,right] at(.9,.9) {$\lambda=(2,2)$};
  \fill[PBgray] (0,0) circle(1.2pt);
  \node[below] at(0,0) {$0$};
  \draw[PBblue,thin] (2.3,2.3)--(3.5,1.7);
  \node[PB label,right,text=PBblue] at(3.5,1.7) {$b=e$};
  \draw[PBorange,thin] (2.7,2.7)--(2.15,3.5);
  \node[PB label,left,text=PBorange] at(2.15,3.5) {$b=s_0$};
  \node[above] at(3.25,3.25) {$\lambda+\Pi^+$};
\end{scope}
\node at(3.1,-.15) {$(a)\quad\mathcal F=\{e,s_0\}$};
\node at(10.3,-.15) {$(b)\quad\theta_b(\lambda)A^-=\lambda+w_0bA^-$};
\end{tikzpicture}
\caption{The two fundamental factors in type $A_2$ and their
dominant endpoint alcoves. The negative parallelogram $\Pi^-$
contains $A^-$ (blue) and $s_0A^-$ (orange). Applying $w_0$ and
translating by $\lambda=(2,2)$ gives the two triangles in
$\lambda+\Pi^+$, where $\Pi^+=-\Pi^-$. The vector $\lambda$
selects the parallelogram, while $b$ selects its triangle.}
\label{fig:alcove-setup}
\end{figure}

\subsection{The finite quantum Bruhat graph}

Write $\rho=\frac12\sum_{\alpha\in\Phi^+}\alpha$. The quantum Bruhat
graph has vertex set $W$. For $u\in W$ and $\alpha\in\Phi^+$, it has
a directed edge $u\longrightarrow us_\alpha$ if
\[
 \ell(us_\alpha)=\ell(u)+1
 \quad\text{or}\quad
 \ell(us_\alpha)=\ell(u)+1-\langle\alpha^\vee,2\rho\rangle.
\]
Its weight is $0$ in the first case and $\alpha^\vee$ in the second.
The total weight of a shortest directed path from $u$ to $v$ is
independent of the shortest path chosen; denote it by
$\operatorname{wt}(u\Rightarrow v)\in Q^\vee$.

We use the following form of Schremmer's Bruhat criterion. To keep
track of conventions, put $A^+=w_0A^-$ and use $\leq_+$ for the
Bruhat order based at $A^+$. In the next statement translations are
on the \emph{right}: $g=wt_\mu$. For $\beta\in\Phi$, put
\[
 L_g(\beta)=\langle\mu,\beta\rangle
        +\mathbf1_{\beta\in\Phi^+}-\mathbf1_{w\beta\in\Phi^+},
 \qquad
 \operatorname{LP}(g)=\{z\in W:L_g(z\alpha)\geq0
                              \ (\alpha\in\Phi^+)\}.
\]
This set is nonempty. The functional $L_g$ is odd on roots; it has
no zero value precisely when $\operatorname{LP}(g)$ consists of one
element, the condition that $g$ lie in a shrunken Weyl chamber.

\begin{theorem}[Schremmer's criterion]\label{fnd:qbg-criterion}
Let $g=wt_\mu$ and $g'=w't_{\mu'}$ be in $W_{\mathrm{aff}}$, viewed
with base alcove $A^+$. Suppose
$\operatorname{LP}(g')=\{z'\}$. For any
$z\in\operatorname{LP}(g)$, one has
\begin{equation}\label{fnd:schremmer-formula}
 g\leq_+g'
 \quad\Longleftrightarrow\quad
 z^{-1}\mu+\operatorname{wt}(z'\Rightarrow z)
       +\operatorname{wt}(wz\Rightarrow w'z')
       \leq_{\mathrm{dom}}(z')^{-1}\mu'.
\end{equation}
\end{theorem}

This is \cite[Corollary~4.4]{schremmer}; its hypothesis concerns the
upper element only. We apply it in the original same-directional
convention of that reference: $A^+$ lies in the dominant chamber.
The isomorphism
\begin{equation}\label{fnd:base-change}
 \phi(x)=w_0xw_0
 \qquad\text{satisfies}\qquad
 x\leq y\ \Longleftrightarrow\ \phi(x)\leq_+\phi(y).
\end{equation}
Consequently the root signs, the graph weights, and $\rho$ in
\eqref{fnd:schremmer-formula} retain their stated conventions.
This change of base alcove is essential when using the criterion
with the negative alcove \eqref{fnd:negative-alcove}; see also
\cite{schremmer-conventions}.

For later use we record its particularly simple dominant form.

\begin{proposition}\label{fnd:dominant-criterion}
If $x=t_\xi r$ and $y=t_\eta s$ belong to
$W_{\mathrm{aff}}^+$, then
\begin{equation}\label{fnd:dominant-formula}
 x\leq y
 \quad\Longleftrightarrow\quad
 \xi+\operatorname{wt}(w_0s^{-1}\Rightarrow w_0r^{-1})
                      \leq_{\mathrm{dom}}\eta.
\end{equation}
\end{proposition}
\begin{proof}
Dominance of $xA^-$ and integrality imply, for every positive root
$\alpha$,
$\langle\xi,\alpha\rangle\geq
 \mathbf1_{r^{-1}\alpha\in\Phi^+}$.
Indeed, $\langle p,r^{-1}\alpha\rangle$ for $p\in A^-$ lies in
$(-1,0)$ or $(0,1)$ according to the sign of $r^{-1}\alpha$.
Write
\[
 \phi(x)=(w_0rw_0)t_{w_0r^{-1}\xi},\qquad z_x=w_0r^{-1}.
\]
A direct substitution gives
\[
 L_{\phi(x)}(z_x\alpha)
 =\langle\xi,\alpha\rangle
     +1-\mathbf1_{r^{-1}\alpha\in\Phi^+}\geq1.
\]
Oddness implies $\operatorname{LP}(\phi(x))=\{z_x\}$.
Moreover $z_x^{-1}(w_0r^{-1}\xi)=\xi$ and
$(w_0rw_0)z_x=w_0$. The corresponding identities hold for $y$.
Applying Theorem~\ref{fnd:qbg-criterion} therefore gives
\eqref{fnd:dominant-formula}, with the second path weight equal to zero.
\end{proof}

\subsection{A uniform threshold for arbitrary lower elements}

The extra left factor in $Y_{A,b}(\lambda)$ prevents a reduction
to dominant lower elements. The following calculation handles the
full interval directly.

Fix $A,b\in\mathcal F$ and a coset $c\in P^\vee/Q^\vee$. Choose
$\lambda_0\in c\cap(P^\vee)^+$ and write
\begin{equation}\label{fnd:coset-coordinates}
 A=t_\zeta v,\qquad
 \theta_b(\lambda_0)=t_{\lambda_0+\delta}s,
 \qquad \zeta\in Q^\vee,\quad v,s\in W.
\end{equation}
Here $\delta\in P^\vee$, $\lambda_0+\delta\in Q^\vee$, and for every
dominant $\lambda\in c$ the geometric definition gives
\begin{equation}\label{fnd:fixed-finite-part}
 \theta_b(\lambda)
 =t_{\lambda-\lambda_0}\theta_b(\lambda_0)
 =t_{\lambda+\delta}s.
\end{equation}
In particular, $s$ and $\delta$ are fixed on the coset.
Every coset has a dominant representative, since adding a sufficiently
large multiple of the sum of the positive coroots makes any coweight
dominant.

\begin{proposition}\label{fnd:full-threshold}
Retain \eqref{fnd:coset-coordinates} and put $z_b=w_0s^{-1}$.
For any $x\in W_{\mathrm{aff}}$, write $\phi(x)=w_xt_{m_x}$ and
choose $z\in\operatorname{LP}(\phi(x))$. Define
\begin{equation}\label{fnd:threshold-definition}
 K_{A,b,c}(x;z)
 =z^{-1}m_x+\operatorname{wt}(z_b\Rightarrow z)
       +\operatorname{wt}(w_xz\Rightarrow w_0v^{-1})-\delta+\zeta.
\end{equation}
Then $K_{A,b,c}(x;z)\in c$ and, for every dominant $\lambda\in c$,
\begin{equation}\label{fnd:threshold-membership}
 x\in J_{A,b}(\lambda)
 \quad\Longleftrightarrow\quad
 K_{A,b,c}(x;z)\leq_{\mathrm{dom}}\lambda.
\end{equation}
\end{proposition}
\begin{proof}
For each $\alpha\in\Phi^+$, the inclusions
$AA^-\subset-C^+$ and $\theta_b(\lambda)A^-\subset C^+$ give
\begin{align}
 \langle\zeta,\alpha\rangle
       +\mathbf1_{v^{-1}\alpha\in\Phi^-}&\leq0,
       \label{fnd:antidominant-inequality}\\
 \langle\lambda+\delta,\alpha\rangle
       +\mathbf1_{s^{-1}\alpha\in\Phi^-}&\geq1.
       \label{fnd:dominant-inequality}
\end{align}
These inequalities include alcoves adjacent to chamber walls.
Set $Y=Y_{A,b}(\lambda)$. Its positive-base, right-translation
coordinates are
\[
 \phi(Y)=w_Yt_{m_Y},\qquad
 w_Y=w_0v^{-1}sw_0,\qquad
 m_Y=w_0s^{-1}(\lambda+\delta-\zeta).
\]
Thus $(z_b)^{-1}m_Y=\lambda+\delta-\zeta$ and
$w_Yz_b=w_0v^{-1}$. More importantly,
\begin{align*}
 L_{\phi(Y)}(z_b\alpha)
 &=\langle\lambda+\delta-\zeta,\alpha\rangle
       +\mathbf1_{s^{-1}\alpha\in\Phi^-}
       -\mathbf1_{v^{-1}\alpha\in\Phi^-}\\
 &=\bigl(\langle\lambda+\delta,\alpha\rangle
          +\mathbf1_{s^{-1}\alpha\in\Phi^-}\bigr)
   -\bigl(\langle\zeta,\alpha\rangle
          +\mathbf1_{v^{-1}\alpha\in\Phi^-}\bigr)\geq1.
\end{align*}
The roots on which $L_{\phi(Y)}$ is positive are exactly $z_b\Phi^+$.
If an element is length positive, its positive system must therefore
be $z_b\Phi^+$; hence $\operatorname{LP}(\phi(Y))=\{z_b\}$.
Theorem~\ref{fnd:qbg-criterion}, followed by
\eqref{fnd:base-change}, now gives
\eqref{fnd:threshold-membership} after subtracting $\delta-\zeta$.
Finally, all terms of \eqref{fnd:threshold-definition} other than
$-\delta$ lie in $Q^\vee$, and $-\delta\equiv\lambda_0$ modulo
$Q^\vee$. This proves the coset assertion.
\end{proof}

The strict lower bound in this proof is uniform in $\lambda$.
In particular, the threshold criterion applies at every dominant
parameter, including parameters on any collection of walls. It imposes
no dominance or regularity condition on the lower element $x$.

\subsection{Intersections and tilings}
\label{fnd:tilings-section}

The threshold separates the dependence on the lower element from
the dependence on the coweight parameter. We first describe the
order-theoretic facts needed to exploit this separation.

\begin{lemma}\label{fnd:meet}
On a coset of $Q^\vee$, the meet is coordinatewise minimum in the
simple-coroot basis. The meet of two dominant coweights is dominant.
The set of dominant coweights below any fixed dominant coweight is
finite.
\end{lemma}
\begin{proof}
Write $\lambda=\sum_i a_i\alpha_i^\vee$ and
$\mu=\sum_i b_i\alpha_i^\vee$. When the two coweights belong to one
coset, all $a_i-b_i$ are integers. The product-order description
\eqref{fnd:dominance} shows that
\begin{equation}\label{fnd:meet-formula}
 \lambda\wedge\mu=\sum_i\min(a_i,b_i)\alpha_i^\vee.
\end{equation}
This vector remains in the same coweight coset. Put
$d_i=\min(a_i,b_i)$. For a simple root $\alpha_j$, choose one input,
say $\lambda$, with $a_j=d_j$. The Cartan signs give
\[
 \left\langle\sum_i d_i\alpha_i^\vee,\alpha_j\right\rangle
 =\langle\lambda,\alpha_j\rangle
   +\sum_{i\ne j}(d_i-a_i)\langle\alpha_i^\vee,\alpha_j\rangle
 \geq0.
\]
This proves the dominance assertion.

A dominant vector has nonnegative simple-coroot coordinates.
For completeness, choose a $W$-invariant inner product and let $q$
be the sum of the negative-coordinate terms of such a vector $p$.
Dominance gives $(p,q)\leq0$. On the other hand, $p-q$ and $q$ have
disjoint coordinate supports and the off-diagonal inner products
of simple coroots are nonpositive, so
$(p,q)=(q,q)+(p-q,q)\geq(q,q)$. Thus $q=0$.
Consequently, for a dominant $\mu\leq_{\mathrm{dom}}\lambda$,
its simple-coroot coordinates lie between
$0$ and the corresponding coordinates of $\lambda$. In each coset
they lie in fixed translates of $\mathbb Z$. There are only finitely
many possibilities.
\end{proof}

\begin{theorem}[Intersection and tiling]\label{fnd:tiling}
Fix $A,b\in\mathcal F$ and a coset $c\in P^\vee/Q^\vee$.
For $\lambda,\mu\in c\cap(P^\vee)^+$,
\begin{equation}\label{fnd:intersection}
 J_{A,b}(\lambda)\cap J_{A,b}(\mu)
       =J_{A,b}(\lambda\wedge\mu).
\end{equation}
The intervals are increasing with the dominance parameter, and
\begin{equation}\label{fnd:tiling-formula}
 J_{A,b}(\lambda)
 =\bigsqcup_{\substack{\mu\in c\cap(P^\vee)^+\\
                       \mu\leq_{\mathrm{dom}}\lambda}}
               \operatorname{PB}_{A,b}(\mu).
\end{equation}
Every boat is nonempty. These statements also hold with the outer
conjugation parameter $\tau\in\Omega$.
\end{theorem}
\begin{proof}
Fix $x$ and choose its threshold in Proposition~\ref{fnd:full-threshold}.
In the product order on $c$,
\[
 K_{A,b,c}(x;z)\leq_{\mathrm{dom}}\lambda,\mu
 \quad\Longleftrightarrow\quad
 K_{A,b,c}(x;z)\leq_{\mathrm{dom}}\lambda\wedge\mu.
\]
Lemma~\ref{fnd:meet} ensures that the meet is an allowed dominant
parameter. This proves \eqref{fnd:intersection} for every lower
element $x$, and the same criterion proves monotonicity.

Monotonicity and the finiteness in Lemma~\ref{fnd:meet} show that
subtracting the intervals for covers in \eqref{fnd:boat-definition}
is equivalent to subtracting the intervals for all strictly smaller
dominant parameters. If $x\in J_{A,b}(\lambda)$, the finite nonempty
set
\[
 \{\mu\in c\cap(P^\vee)^+:\mu\leq_{\mathrm{dom}}\lambda,
                                  \ x\in J_{A,b}(\mu)\}
\]
has a minimal element, and $x$ lies in its boat. If $x$ lay in the
boats for two different parameters $\mu_1,\mu_2$, the intersection
identity would place it in $J_{A,b}(\mu_1\wedge\mu_2)$. The meet is
strictly smaller than at least one input, contradicting the boat
definition. This proves \eqref{fnd:tiling-formula}.

To prove nonemptiness, take $x=Y_{A,b}(\mu)$. In
\eqref{fnd:threshold-definition} its unique length-positive element
is $z_b$, both path weights vanish, and its threshold is $\mu$.
Thus
\begin{equation}\label{fnd:endpoint-order}
 Y_{A,b}(\mu)\leq Y_{A,b}(\lambda)
 \quad\Longleftrightarrow\quad \mu\leq_{\mathrm{dom}}\lambda,
\end{equation}
so this endpoint lies in its boat. Conjugating by $\tau$ proves all
the statements with an outer parameter.
\end{proof}

For the original dominant family there is also a useful symmetry.

\begin{lemma}\label{fnd:left-invariance}
If $y\in W_{\mathrm{aff}}^+$, then $[e,y]$ is invariant under left
multiplication by $W$. In particular, $\operatorname{PB}_{e,b}(\lambda)$
has this invariance and
\begin{equation}\label{fnd:dominant-cardinality}
 |\operatorname{PB}_{e,b}(\lambda)|
 =|W|\,|\operatorname{PB}_{e,b}(\lambda)
                         \cap W_{\mathrm{aff}}^+|.
\end{equation}
\end{lemma}
\begin{proof}
For a finite simple reflection $s_i$, the wall
$\langle p,\alpha_i\rangle=0$ separates $A^-$ from $yA^-$, so
$s_i y<y$. If $x\leq y$, then $s_i x<x$ implies $s_i x\leq y$;
if $x<s_i x$, the Coxeter lifting property gives $s_i x\leq y$.
Iteration proves invariance. The defining intervals for
$\operatorname{PB}_{e,b}(\lambda)$ all have dominant endpoints,
so the boat inherits it. Every left $W$-orbit of alcoves has exactly
one dominant alcove, because the finite reflection hyperplanes
divide $V$ into Weyl chambers. The action is free, proving
\eqref{fnd:dominant-cardinality}.
\end{proof}

\subsection{Dominant closure and the boat parameter}

The threshold need not itself be dominant. Its least dominant upper
bound supplies an intrinsic label for the boat containing $x$.

\begin{proposition}\label{fnd:closure}
Every $\kappa\in P^\vee$ has a unique least dominant upper bound
$\operatorname{cl}^+(\kappa)$ in its $Q^\vee$ coset. Starting at
$\kappa$, repeatedly choose an index $j$ with
$\langle\kappa,\alpha_j\rangle<0$ and replace
\begin{equation}\label{fnd:closure-algorithm}
 \kappa\longleftarrow\kappa+
 \left\lceil-\frac{\langle\kappa,\alpha_j\rangle}{2}\right\rceil
 \alpha_j^\vee.
\end{equation}
The process terminates at $\operatorname{cl}^+(\kappa)$ independently
of the indices chosen.
\end{proposition}
\begin{proof}
Let $2\rho^\vee$ be the sum of the positive coroots. Since it belongs
to $Q^\vee$ and $\langle2\rho^\vee,\alpha_i\rangle=2$ for every
simple root, $\kappa+N(2\rho^\vee)$ is a dominant upper bound for
sufficiently large integer $N$.

Let $\gamma$ be a current iterate and let $\lambda$ be any dominant
upper bound of it. Write
$\lambda-\gamma=\sum_i b_i\alpha_i^\vee$ with nonnegative integers
$b_i$. If $\langle\gamma,\alpha_j\rangle<0$, then
\[
 0\leq\langle\lambda,\alpha_j\rangle
 =\langle\gamma,\alpha_j\rangle+2b_j+
       \sum_{i\ne j}b_i\langle\alpha_i^\vee,\alpha_j\rangle
 \leq\langle\gamma,\alpha_j\rangle+2b_j.
\]
Thus $b_j\geq\lceil-\langle\gamma,\alpha_j\rangle/2\rceil$.
Each update stays below every dominant upper bound of the original
input. Fix one such bound. The nonnegative integer
$\sum_i b_i$ relative to this bound strictly decreases at each
update, proving termination. The terminal iterate is dominant,
above the input, and below every dominant upper bound of the input.
It is therefore the unique least one.
\end{proof}

\begin{corollary}\label{fnd:boat-label}
With the notation of Proposition~\ref{fnd:full-threshold},
\begin{equation}\label{fnd:boat-label-formula}
 x\in\operatorname{PB}_{A,b}(\lambda)
 \quad\Longleftrightarrow\quad
 \operatorname{cl}^+\bigl(K_{A,b,c}(x;z)\bigr)=\lambda.
\end{equation}
This closure is independent of the choice
$z\in\operatorname{LP}(\phi(x))$. For each fixed $A,b,c$, the boats
with dominant parameters in $c$ partition all of $W_{\mathrm{aff}}$.
For the outer family, the label of $x$ is obtained by applying the
same formula to $\tau^{-1}x\tau$.
\end{corollary}
\begin{proof}
By dominant closure,
\eqref{fnd:threshold-membership} is equivalent to
$\operatorname{cl}^+(K_{A,b,c}(x;z))\leq_{\mathrm{dom}}\lambda$.
Thus the dominant upper parameters of $x$ form the principal upper
set generated by that closure. The boat definition identifies its
least member, proving \eqref{fnd:boat-label-formula}.
Every choice of $z$ describes the same upper set, so its least
member is independent of that choice. Existence of the closure
also places every $x$ in exactly one of these boats. The assertion
for $\tau$ follows by conjugation.
\end{proof}

The last partition is taken separately for each coweight coset.
Neither its existence nor the finite-interval tiling requires a
case distinction by root type.

\begin{figure}[htbp]
\centering
\input{figures/dominant_tiling}
\caption{An exact type-$A_2$ tiling for $A=b=e$ and
$\lambda=(4,4)$. Left: the 61 dominant alcoves of
$J_{e,e}(\lambda)$, partitioned into the dominant sections of
13 paper boats. Right:
the 13 dominant parameters $\mu\leq_{\mathrm{dom}}\lambda$
in the same coroot-lattice coset. A number identifies both a
parameter and its boat. Thick outlines distinguish individual
boats; colors record $z(\mu)$, as in Figure~\ref{fig:zone-map}.
Faint unnumbered points on the right are coweights in other cosets
and do not label tiles of this interval. The whole interval has
$6\cdot61=366$ alcoves.}
\label{fig:dominant-tiling}
\end{figure}
\FloatBarrier

\section{Saturated slices and counting polynomials}
\label{cnt:section}
\label{sec:lattice-slices}

The passage from Bruhat intervals to lattice points has two parts. A
subword calculation determines the possible translation labels, while a
convexity consequence of the quantum Bruhat criterion shows that these
labels have no lattice holes. Both arguments work in every reduced
crystallographic type.

We retain the conventions of Section~\ref{fnd:conventions}. In particular,
$W$ is finite, the base alcove is $A^-$, and
$\sigma_\lambda\in\Omega$ is chosen so that
$\sigma_\lambda(0)\equiv\lambda\pmod{Q^\vee}$. Write
\[
 \Pi_\lambda=\operatorname{Conv}(W\lambda),\qquad
 S_\lambda=\Pi_\lambda\cap(\lambda+Q^\vee).
\]
For $a\in W_{\mathrm{aff}}$, define the finite translation-label set and
its convex hull by
\begin{equation}\label{cnt:translation-polytope}
 T_a=\{v_z^{-1}\eta_z:z=t_{\eta_z}v_z\leq a\},\qquad
 R_a=\operatorname{Conv}(T_a).
\end{equation}
Thus $T_a\subset Q^\vee$, and inversion gives the useful alternative
description
\begin{equation}\label{cnt:inverse-labels}
 R_a=-\operatorname{Conv}\{u(0):u\leq a^{-1}\}.
\end{equation}

\subsection{Convexity with a fixed finite part}

We first record the form of the quantum Bruhat criterion needed for
convexity. As in Theorem~\ref{fnd:qbg-criterion}, coordinates
$g=wt_\mu$ refer to the \emph{positive} base alcove, and
$\operatorname{wt}$ denotes the weight of a shortest directed quantum
Bruhat path. The change of base from our conventions is
$\phi(x)=w_0xw_0$. It sends $A^-$ to $A^+=w_0A^-$, and hence identifies
the respective Coxeter systems and Bruhat orders. The original
same-directional convention of \cite{schremmer} is used only after this
change of base; its formulas are not applied directly to $A^-$.

\begin{lemma}[An all-directions criterion]\label{cnt:all-directions}
Suppose $y=w_yt_{\mu_y}$ has a unique length-positive element
$u$. For arbitrary $x=w_xt_{\mu_x}$ in the same extended
affine component,
\begin{equation}\label{cnt:all-directions-equation}
 x\leq y\quad\Longleftrightarrow\quad
 z^{-1}\mu_x+\operatorname{wt}(u\Rightarrow z)
 +\operatorname{wt}(w_xz\Rightarrow w_yu)
 \leq_{\mathrm{dom}}u^{-1}\mu_y
 \quad\text{for every }z\in W.
\end{equation}
\end{lemma}
\begin{proof}
Schremmer's Theorem~1.1 gives the same assertion with, for each $z$, an
existentially chosen upper direction in place of $u$. A direction that
is not length positive can be adjusted by a reflection with negative
length functional. These adjustments terminate at a length-positive
direction \cite[Definition~2.2 and the paragraph following it]{schremmer}.
Lemma~4.3(b) of that paper preserves the required inequality under each
\emph{upper} adjustment. The terminal direction is necessarily $u$.
This proves necessity with the upper direction fixed for all $z$.
Conversely, the displayed inequalities provide the witnesses required
by Theorem~1.1. In particular, no restriction to length-positive
\emph{lower} directions is being made here.
\end{proof}

\begin{lemma}[Lattice convexity of a finite-part slice]
\label{cnt:lattice-convexity}
Let $Y=A^{-1}\theta_b(\lambda)$, where $A,b\in\mathcal F$ and
$\lambda$ is dominant integral. For fixed $q\in W$, the set
\[
 D_q(\lambda)=\{\nu\in\lambda+Q^\vee:
            qt_\nu\sigma_\lambda^{-1}\leq Y\}
\]
is the intersection of a convex real polyhedron with
$\lambda+Q^\vee$. Consequently
\begin{equation}\label{cnt:convex-hull-saturation}
 D_q(\lambda)=\operatorname{Conv}(D_q(\lambda))
                            \cap(\lambda+Q^\vee).
\end{equation}
\end{lemma}
\begin{proof}
We spell out why the upper element meets the hypothesis of
Lemma~\ref{cnt:all-directions}, including when $\lambda$ lies on a wall.
Write $A=t_\zeta v$ and $\theta_b(\lambda)=t_\eta s$.
Antidominance of $AA^-$ and dominance of $\theta_b(\lambda)A^-$ imply,
for $\alpha\in\Phi^+$,
\[
 \langle\zeta,\alpha\rangle+\mathbf1_{v^{-1}\alpha\in\Phi^-}\leq0,
 \qquad
 \langle\eta,\alpha\rangle+\mathbf1_{s^{-1}\alpha\in\Phi^-}\geq1.
\]
Indeed each root has values strictly between $-1$ and $0$, or between
$0$ and $1$, on the appropriate finite translate of $A^-$; the
translation pairings are integral. In positive-base coordinates,
\[
 \phi(Y)=w_Yt_{\mu_Y},\qquad
 w_Y=w_0v^{-1}sw_0,\quad
 \mu_Y=w_0s^{-1}(\eta-\zeta).
\]
For $u=w_0s^{-1}$, substitution in the length functional gives
\begin{align*}
 L_{\phi(Y)}(u\alpha)
 &=\langle\eta-\zeta,\alpha\rangle
       +\mathbf1_{s^{-1}\alpha\in\Phi^-}
       -\mathbf1_{v^{-1}\alpha\in\Phi^-}\geq1.
\end{align*}
The functional is odd on roots, so $u$ is its unique length-positive
element. This is a strict bound at every parameter, rather than a
large-parameter argument.

Put $\sigma_\lambda^{-1}=t_dk$. For
$x_\nu=qt_\nu\sigma_\lambda^{-1}$, direct multiplication gives
\[
 \phi(x_\nu)=w_xt_{\mu_\nu},\qquad
 w_x=w_0qkw_0,\qquad
 \mu_\nu=w_0k^{-1}(\nu+d).
\]
Thus the lower finite part is constant and its translation coordinate
is affine in $\nu$. Apply Lemma~\ref{cnt:all-directions} to
$\phi(x_\nu)$ and $\phi(Y)$. Replace each dominance inequality by
membership in the real nonnegative simple-coroot cone. The resulting
conditions define a convex real polyhedron $H$.

For $\nu\in\lambda+Q^\vee$, both affine elements belong to
$W_{\mathrm{aff}}$. The difference of the two sides of every inequality
therefore belongs to $Q^\vee$. Since the simple coroots are a lattice
basis, its membership in the real cone is equivalent to membership in
the integral nonnegative cone. Hence $D_q(\lambda)=H\cap
(\lambda+Q^\vee)$. The inclusion
$\operatorname{Conv}(D_q(\lambda))\subset H$ proves
\eqref{cnt:convex-hull-saturation}.
\end{proof}

\subsection{The exact slice formula}

We use the standard base-interval identity
\begin{equation}\label{cnt:base-blocks}
 [e,\theta_e(\lambda)]
 =\bigsqcup_{\nu\in S_\lambda}Wt_\nu\sigma_\lambda^{-1}.
\end{equation}
It is the block form of \cite[Proposition~3.1 and Theorem~3.2]{size}.
For clarity, the usual version uses the right blocks
$t_\nu W\sigma_\lambda^{-1}$. Their \emph{whole union} agrees with
\eqref{cnt:base-blocks}, since $S_\lambda$ is $W$-invariant and
$t_\nu w=wt_{w^{-1}\nu}$; individual blocks with the same label need
not agree. The root-system input in that identity is the saturated
weight-set formula
\[
 \operatorname{wt}V(\lambda)
   =\operatorname{Conv}(W\lambda)\cap(\lambda+Q^\vee)
\]
for the root datum dual to $\Phi$. This formula is valid for every
finite root system; see \cite[Section~2, Remark~1]{weights}. It does
not require a tensor-product saturation theorem in the given type.
Accordingly \eqref{cnt:base-blocks} includes all coweight cosets and
singular dominant coweights.

\begin{lemma}[Length-additive factorization]\label{cnt:length-additivity}
For $A,b\in\mathcal F$,
\begin{align}
 \theta_b(\lambda)
  &=\theta_e(\lambda)
         (\sigma_\lambda b\sigma_\lambda^{-1}),\label{cnt:right-factorization}\\
 \ell(A^{-1}\theta_b(\lambda))
  &=\ell(A)+\ell(\theta_e(\lambda))+\ell(b).
                                                   \label{cnt:total-length}
\end{align}
Both products in the resulting three-factor expression are length
additive, without a regularity assumption on $\lambda$.
\end{lemma}
\begin{proof}
The endpoint formula accompanying Definition~\ref{fnd:endpoints} gives
\eqref{cnt:right-factorization}. Here is also a geometric check of
additivity. For a positive root $\alpha$, denote by $k_Z(\alpha)$
the integer such that its values on $ZA^-$ lie in
$(k_Z(\alpha),k_Z(\alpha)+1)$. The base integer is $-1$.
Since $bA^-$ is antidominant,
$k_b(\alpha)\leq-1$. On $\theta_b(\lambda)A^-
=\lambda+w_0bA^-$ the strip integer is
\[
 \langle\lambda,\alpha\rangle-1-k_b(-w_0\alpha)\geq0.
\]
Counting separating root hyperplanes therefore gives
\[
 \ell(\theta_b(\lambda))
  =\sum_{\alpha>0}(\langle\lambda,\alpha\rangle
                                      -k_b(-w_0\alpha))
  =\ell(\theta_e(\lambda))+\ell(b).
\]
Finally $AA^-$ is antidominant and $\theta_b(\lambda)A^-$ is
dominant. The number of hyperplanes between them is
\[
 \sum_{\alpha>0}
       (k_{\theta_b(\lambda)}(\alpha)-k_A(\alpha))
       =\ell(\theta_b(\lambda))+\ell(A).
\]
Applying $A^{-1}$ identifies this number with
$\ell(A^{-1}\theta_b(\lambda))$, proving the claim. This also proves
the length statement used in \cite[Corollary~2.8]{boat} directly.
\end{proof}

\begin{theorem}[Saturated finite-part slices]\label{cnt:slices}
\label{cnt:slice-saturation}
For $A,b\in\mathcal F$, every dominant integral $\lambda$, and every
$q\in W$,
\begin{equation}\label{cnt:slice-formula}
 \begin{split}
 D_q(\lambda)
 &=S_\lambda+T_b+(-q^{-1}T_A)\\
 &=\bigl(\Pi_\lambda+R_b+(-q^{-1}R_A)\bigr)
                                  \cap(\lambda+Q^\vee).
 \end{split}
\end{equation}
The signs in parentheses denote linear images of sets; all additions
are Minkowski sums.
\end{theorem}
\begin{proof}
By Lemma~\ref{cnt:length-additivity} and the subword property,
\[
 [e,\theta_b(\lambda)]
   =[e,\theta_e(\lambda)]\,
                    \sigma_\lambda[e,b]\sigma_\lambda^{-1}.
\]
For $z=t_\xi r\leq b$, multiplication of a base block gives
\[
 Wt_\nu\sigma_\lambda^{-1}\sigma_\lambda z\sigma_\lambda^{-1}
       =Wt_{r^{-1}(\nu+\xi)}\sigma_\lambda^{-1}.
\]
Since $r^{-1}S_\lambda=S_\lambda$, the set of left-orbit labels is
$S_\lambda+T_b$. In particular, for each finite part $q$, precisely
these labels occur in $[e,\theta_b(\lambda)]$.

Again by additivity,
\[
 J_{A,b}(\lambda)=[e,A^{-1}]\,[e,\theta_b(\lambda)].
\]
If $u=t_\eta v\leq A^{-1}$, then
\[
 u(q't_\nu\sigma_\lambda^{-1})
       =(vq')t_{\nu+(vq')^{-1}\eta}\sigma_\lambda^{-1}.
\]
For any fixed target finite part $q=vq'$, the available translation
parts $\eta$ are exactly $-T_A$: inversion sends
$t_\xi r\leq A$ to $t_{-r^{-1}\xi}r^{-1}\leq A^{-1}$.
This proves the first equality of \eqref{cnt:slice-formula}.

Every $w\lambda$ belongs to $\lambda+Q^\vee$, because
$s_i\lambda-\lambda=-\langle\lambda,\alpha_i\rangle\alpha_i^\vee$.
Thus $\operatorname{Conv}(S_\lambda)=\Pi_\lambda$. Taking convex
hulls in the first equality yields
\[
 \operatorname{Conv}(D_q(\lambda))
       =\Pi_\lambda+R_b+(-q^{-1}R_A).
\]
Lemma~\ref{cnt:lattice-convexity} gives the second equality. Notice
that convexity was established for the actual Bruhat slice; no
general assertion that lattice points commute with Minkowski sums
has been used.
\end{proof}

\subsection{A common Coxeter fan}

We regard the normal fan of a polytope in
$M_{\mathbb R}$, $M=Q^\vee$, as a fan in
$N_{\mathbb R}$, $N=\operatorname{Hom}(M,\mathbb Z)$. An invariant
inner product identifies the relevant chambers with the usual finite
Weyl chambers. Let $\Sigma$ denote this Coxeter fan.

\begin{theorem}[The normal fan of a translation polytope]
\label{cnt:coxeter-fan}
For every $a\in W_{\mathrm{aff}}$, the support function of $R_a$ is
linear on each closed cone of $\Sigma$. Equivalently, $\Sigma$ refines
the normal fan of $R_a$. In particular this holds for every fixed
polytope
\begin{equation}\label{cnt:fixed-deformation}
 H_q=R_b+(-q^{-1}R_A).
\end{equation}
\end{theorem}
\begin{proof}
We use the root-edge theorem for Bruhat interval polytopes in a
dualizable Coxeter root datum: at a regular dominant weight, every
edge of such a polytope is parallel to a real root
\cite[Section~5.2, Lemmas~5.2.4--5.2.5]{barkley}. The standard
symmetrizable untwisted affine datum is dualizable, so the theorem
applies in every length type.

Here are the projection and singular-weight details. Normalize the
root system componentwise; it suffices to give these details in one
irreducible component, since Bruhat intervals, orbit polytopes, and
Coxeter fans are products over the components. Normalize the
invariant form so that the highest root $\theta$ has squared length
$2$, and identify the finite weight and coweight spaces by this form.
Let $\Lambda_0$ be the level-one affine fundamental weight with zero
finite part. In the positive-alcove realization, the finite part of
$s_0\Lambda_0$ is $\theta=\theta^\vee$; at level one the generator
acts by $x\mapsto s_\theta x+\theta^\vee$. The other generators act
by the finite simple reflections. Consequently negative finite
projection, denoted $\pi_-$, intertwines this action with our
negative-alcove realization and satisfies
\[
                  \pi_-(u\Lambda_0)=u(0).
\]
No identification of short roots with short coroots is asserted here:
only their directions are needed, and a root and its coroot are
parallel.

Choose a regular dominant affine weight $\varrho$ and put
$\Lambda_\epsilon=\Lambda_0+\epsilon\varrho$, $\epsilon>0$.
The finite polytope
\[
 B_\epsilon=\operatorname{Conv}
                  \{u\Lambda_\epsilon:u\leq a^{-1}\}
\]
has all edges in real affine-root directions. Every edge of a linear
projection of a polytope is parallel to the nonzero image of some
edge of the original polytope. To see this, expose the projected edge
by a functional and pull back its maximizing face. That face maps
onto the edge, and its connected edge graph must contain an edge
with distinct endpoint images. Finite projection sends a real affine
root to a finite root. Hence every edge of
$\pi_-(B_\epsilon)$ is parallel to a finite coroot.

A maximizing vertex can change only when the supporting functional
is perpendicular to an edge. Within an open Weyl chamber no such
perpendicularity is possible for a coroot direction. The support
function of $\pi_-(B_\epsilon)$ is therefore linear on that chamber,
and by continuity on its closure. The interval $[e,a^{-1}]$ is finite,
so its projected vertex coordinates and support functions converge
as $\epsilon\to0$. The limit is
$\operatorname{Conv}\{u(0):u\leq a^{-1}\}$. A pointwise limit of
linear functions on any fixed chamber is linear there. Equation
\eqref{cnt:inverse-labels} proves the assertion for $R_a$.

Finally $W$ and multiplication by $-1$ preserve the Coxeter fan.
Support functions add under Minkowski addition. These facts prove
the assertion for $H_q$, including types in which $-1\notin W$.
\end{proof}

\subsection{One polynomial on the whole parameter orthant}

Put
\begin{equation}\label{cnt:fundamental-polytopes}
 Q_i=\Pi_{\omega_i^\vee}-\omega_i^\vee,
 \qquad B_\lambda=\Pi_\lambda-\lambda.
\end{equation}
Every vertex of $Q_i$ belongs to $M=Q^\vee$, by the simple-reflection
calculation in the proof of Theorem~\ref{cnt:slices}. Moreover
\begin{equation}\label{cnt:minkowski-orbit}
 B_\lambda=\sum_{i=1}^n m_iQ_i,
 \qquad \lambda=\sum_{i=1}^n m_i\omega_i^\vee.
\end{equation}
Indeed, on a fixed Weyl chamber the same Weyl translate maximizes
each of the dominant fundamental orbit polytopes. Their support
functions consequently add to that of $\Pi_\lambda$. Translation
gives \eqref{cnt:minkowski-orbit}.

\begin{theorem}[Global interval counting polynomial]
\label{cnt:polynomial}
For fixed $A,b\in\mathcal F$, there is a polynomial
$P_{A,b}\in\mathbb Q[m_1,\ldots,m_n]$ of total degree exactly $n$
such that, for all $m_i\in\mathbb Z_{\geq0}$,
\begin{equation}\label{cnt:counting-formula}
 \begin{split}
 |J_{A,b}(\lambda)|=P_{A,b}(m)
   =\sum_{q\in W}
        \#\left(\left(H_q+\sum_i m_iQ_i\right)\cap M\right).
 \end{split}
\end{equation}
Its highest homogeneous part is
\begin{equation}\label{cnt:leading-term}
 P_{A,b}^{[n]}(m)=|W|\operatorname{Vol}_{M}(\Pi_\lambda).
\end{equation}
Here volume is Euclidean volume divided by the covolume of $M$,
with no dimension factorial. The same polynomial counts the
length-zero conjugate interval $J_{A,b}^{\tau}(\lambda)$ for every
fixed $\tau\in\Omega$.
\end{theorem}
\begin{proof}
The expressions $qt_\nu\sigma_\lambda^{-1}$, with $q\in W$ and
$\nu\in\lambda+M$, are unique. Sum the cardinalities in
Theorem~\ref{cnt:slices}, then translate each slice by $-\lambda$.
This gives \eqref{cnt:counting-formula}; there is no further factor
$|W|$ outside the sum. All its polytopes are fixed $M$-lattice
polytopes, apart from the displayed nonnegative integral dilations.

The multivariate Bernstein--McMullen theorem
\cite[Theorem~4.6]{ehrhart}, applied to
$H_q,Q_1,\ldots,Q_n$ with the coefficient of $H_q$ set equal to
$1$, gives a single polynomial of degree at most $n$. That theorem
includes zero dilation parameters, so this is one polynomial on the
entire orthant, simultaneously for all coweight cosets. Its degree-$n$
part in $m$ is the volume of $\sum_i m_iQ_i$: terms involving a
positive power of the fixed-polytope parameter have smaller degree
in $m$. Each summand has the same leading part, proving
\eqref{cnt:leading-term}. For strictly positive $m_i$ the orbit
polytope is full dimensional, so that part is nonzero. Finally
length-zero conjugation is an automorphism of the affine Coxeter
system and preserves interval cardinalities.
\end{proof}

The normal-fan statement was not needed for the saturation or
polynomiality arguments themselves. It will be essential for
expressing all homogeneous parts using the particular faces of
$\Pi_\lambda$ prescribed in the geometric formula.

\section{Levi faces and translations of boundary layers}
\label{geom:section}
\label{sec:levi-blocks}

The slice formula reduces a paper boat to a boundary layer of a
Weyl-orbit polytope with a fixed Minkowski summand.  We prove that
this boundary layer has a disjoint decomposition into differences of
Levi faces.  Its pieces have explicit translation vectors throughout
each zone.  The argument concerns lattice sets, before taking
cardinalities.

Write $m_i=\langle\lambda,\alpha_i\rangle$ for the Dynkin coordinates
of a dominant coweight and set
\begin{equation}
 z(\lambda)=(\min(m_1,2),\ldots,\min(m_n,2)).
 \label{geom:zone-label}
\end{equation}
A \emph{zone} is a fibre of this map on $(P^\vee)^+$.  Fix a zone and
put
\[
 H=\{i:m_i\ge2\},\qquad J=[n]\setminus H,\qquad
 Q_J^\vee=\sum_{j\in J}\mathbb Z\alpha_j^\vee.
\]
The coordinates on $J$ are fixed at $0$ or $1$; only those on $H$
can vary.  We use $W_J=\langle s_j:j\in J\rangle$ and
$\Pi_\nu=\operatorname{Conv}(W\nu)$.

Figure~\ref{fig:zone-map} displays the nine rank-two zones. It is a
diagram of integer parameters, rather than a decomposition of the
continuous apartment into alcoves.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  line cap=round,line join=round,>=latex]
  \tikzset{
    zonecard/.style={rounded corners=2pt,line width=.45pt},
    sample/.style={circle,draw,line width=.75pt,inner sep=3.4pt},
    samplelabel/.style={fill=white,inner sep=1.2pt,font=\small}
  }

  \foreach \i in {1,...,5}{
    \draw[PBgray!15,line width=.35pt] (\i,-.08)--(\i,5.08);
    \draw[PBgray!15,line width=.35pt] (-.08,\i)--(5.08,\i);
  }
  \draw[->,PBgray!90,line width=.65pt] (-.18,0)--(5.72,0)
    node[right] {$m_1$};
  \draw[->,PBgray!90,line width=.65pt] (0,-.18)--(0,5.72)
    node[above] {$m_2$};
  \node[below left,inner sep=3pt] at (0,0) {$0$};
  \foreach \i in {1,...,5}{
    \draw[PBgray!70,line width=.45pt] (\i,-.055)--(\i,.055);
    \draw[PBgray!70,line width=.45pt] (-.055,\i)--(.055,\i);
    \node[below,inner sep=3pt,font=\scriptsize] at (\i,0) {$\i$};
    \node[left,inner sep=3pt,font=\scriptsize] at (0,\i) {$\i$};
  }

  \fill[PBgray] (0,0) circle[radius=2.25pt];
  \fill[PBblue] (1,0) circle[radius=2.25pt];
  \foreach \i in {2,...,5}
    \fill[PBteal] (\i,0) circle[radius=2.25pt];
  \fill[PBviolet] (0,1) circle[radius=2.25pt];
  \fill[PBorange] (1,1) circle[radius=2.25pt];
  \foreach \i in {2,...,5}
    \fill[PBred] (\i,1) circle[radius=2.25pt];
  \foreach \j in {2,...,5}{
    \fill[PBteal!65!PBblue] (0,\j) circle[radius=2.25pt];
    \fill[PBviolet!60!PBred] (1,\j) circle[radius=2.25pt];
    \foreach \i in {2,...,5}
      \fill[PBblue!55!PBteal] (\i,\j) circle[radius=2.25pt];
  }

  \node[PBteal,font=\scriptsize] at (5.36,0) {$\cdots$};
  \node[PBred,font=\scriptsize] at (5.36,1) {$\cdots$};
  \foreach \j in {2,...,5}
    \node[PBblue!55!PBteal,font=\scriptsize] at (5.36,\j) {$\cdots$};
  \node[PBteal!65!PBblue,font=\scriptsize] at (0,5.36) {$\vdots$};
  \node[PBviolet!60!PBred,font=\scriptsize] at (1,5.36) {$\vdots$};
  \foreach \i in {2,...,5}
    \node[PBblue!55!PBteal,font=\scriptsize] at (\i,5.36) {$\vdots$};
  \node[PBblue!55!PBteal,font=\scriptsize] at (5.36,5.36) {$\ddots$};

  \node[sample,PBblue!55!PBteal] at (2,2) {};
  \node[sample,PBblue!55!PBteal] at (3,2) {};
  \draw[->,PBblue!55!PBteal,line width=.8pt]
    (2.13,2.15) to[bend left=22] (2.87,2.15);
  \node[samplelabel,text=PBblue!55!PBteal,below] at (2,1.82) {$\lambda$};
  \node[samplelabel,text=PBblue!55!PBteal,below] at (3,1.82) {$\mu$};
  \node[sample,PBviolet!60!PBred] at (1,2) {};
  \node[sample,PBviolet!60!PBred] at (1,3) {};
  \draw[->,PBviolet!60!PBred,line width=.8pt]
    (1.15,2.13) to[bend right=22] (1.15,2.87);
  \node[samplelabel,text=PBviolet!60!PBred,left] at (.81,2) {$\lambda'$};
  \node[samplelabel,text=PBviolet!60!PBred,left] at (.81,3) {$\mu'$};

  \node[anchor=north,font=\small,align=center] at (2.65,-.58)
    {$\displaystyle z:\mathbb Z_{\ge0}^{2}\longrightarrow\{0,1,2\}^{2}$\\[4pt]
     $z(m)=(\min(m_1,2),\min(m_2,2))$};

  \node at (9.43,5.64) {$z=(z_1,z_2)$};
  \node[font=\scriptsize] at (7.925,5.05) {$m_1=0$};
  \node[font=\scriptsize] at (9.375,5.05) {$m_1=1$};
  \node[font=\scriptsize] at (10.825,5.05) {$m_1\in\mathbb Z_{\ge2}$};
  \node[anchor=east,font=\scriptsize] at (7.04,4.43)
    {$m_2\in\mathbb Z_{\ge2}$};
  \node[anchor=east,font=\scriptsize] at (7.04,3.58) {$m_2=1$};
  \node[anchor=east,font=\scriptsize] at (7.04,2.73) {$m_2=0$};
  \foreach \xx/\yy/\cc/\zz in {
      7.925/2.73/PBgray/{(0,0)},
      9.375/2.73/PBblue/{(1,0)},
      10.825/2.73/PBteal/{(2,0)},
      7.925/3.58/PBviolet/{(0,1)},
      9.375/3.58/PBorange/{(1,1)},
      10.825/3.58/PBred/{(2,1)},
      7.925/4.43/{PBteal!65!PBblue}/{(0,2)},
      9.375/4.43/{PBviolet!60!PBred}/{(1,2)},
      10.825/4.43/{PBblue!55!PBteal}/{(2,2)}}{
    \path[zonecard,draw=\cc!65,fill=\cc!7]
      (\xx-.67,\yy-.34) rectangle (\xx+.67,\yy+.34);
    \fill[\cc] (\xx-.39,\yy) circle[radius=2pt];
    \node[text=\cc,anchor=west,inner sep=0pt] at (\xx-.22,\yy) {$\zz$};
  }

  \node[anchor=north west,text=PBblue!55!PBteal,align=left]
    at (6.83,1.94) {$\lambda=(2,2),\quad\mu=(3,2)$\\[2pt]
      $z(\lambda)=z(\mu)=(2,2)$\\[2pt]
      $H=\{1,2\},\quad J=\varnothing$};
  \node[anchor=north west,text=PBviolet!60!PBred,align=left]
    at (6.83,-.12) {$\lambda'=(1,2),\quad\mu'=(1,3)$\\[2pt]
      $z(\lambda')=z(\mu')=(1,2)$\\[2pt]
      $H=\{2\},\quad J=\{1\}$};
\end{tikzpicture}
\caption{The rank-two parameter zones $Z_{ij}=z^{-1}(i,j)$.
The symbols $0$, $1$, and $2$ in a zone label mean, respectively,
the coordinate values $0$, $1$, and all integers at least $2$.
Colors group integer points; they do not represent additional
continuous regions. The arrows join parameters in a single zone:
an interior pair in $Z_{22}$ and a boundary pair in $Z_{12}$.}
\label{fig:zone-map}
\end{figure}

\subsection{Lower covers and the boundary operator}

Let $C_{ij}=\langle\alpha_j^\vee,\alpha_i\rangle$ be the Cartan
matrix.  For a vector $d=(d_i)\in\mathbb Z_{\ge0}^n$, write
$d^\vee=\sum_i d_i\alpha_i^\vee$.  Thus $\lambda-d^\vee$ is
dominant precisely when $Cd\le m$, componentwise.

\begin{lemma}[The cover data in a zone]
\label{geom:cover-data}
The lower covers of $\lambda$ in its dominant-coweight coset are
$\lambda-d^\vee$, where $d$ ranges over the componentwise minimal
nonzero solutions of $Cd\le m$.  This finite list has the form
\begin{equation}
 \mathcal D(\lambda)=\{e_i:i\in H\}\sqcup\mathcal D_J,
 \label{geom:cover-list}
\end{equation}
where every vector in $\mathcal D_J$ is supported on $J$, and
$\mathcal D_J$ depends only on the fixed coordinates $m_j$, $j\in J$.
If $E\subseteq\mathcal D(\lambda)$ and
\begin{equation}
 \beta_E=\sum_i\max_{d\in E}d_i\,\alpha_i^\vee,
 \qquad \beta_\varnothing=0,
 \label{geom:cover-maximum}
\end{equation}
then $\lambda-\beta_E$ is dominant.
\end{lemma}
\begin{proof}
Dominance order in the coset is the componentwise order on
simple-coroot coefficients.  A lower parameter is maximal exactly
when its nonzero decrement is minimal among the feasible vectors.
There are finitely many lower dominant parameters: they lie in the
bounded set $\Pi_\lambda\cap(\lambda+Q^\vee)$.

If $i\in H$, then $e_i$ is feasible, since $C_{ii}=2$ and the
off-diagonal Cartan entries are nonpositive.  A minimal feasible
vector with a positive $i$-th coordinate must therefore be $e_i$.
All other minimal vectors are supported on $J$.  For such a vector,
the inequalities indexed by $H$ are automatic, so feasibility and
minimality depend only on $m_J$.

Finally, let $D_i=\max_{d\in E}d_i$.  For each $i$, choose
$d^{(i)}\in E$ attaining $D_i$.  Nonpositive off-diagonal entries give
\[
 (CD)_i=2D_i+\sum_{j\ne i}C_{ij}D_j
       \le 2d_i^{(i)}+\sum_{j\ne i}C_{ij}d_j^{(i)}
       \le m_i.
\]
This proves dominance; the empty subset is immediate.
\end{proof}

Let $R$ be a $Q^\vee$-lattice polytope whose normal fan coarsens the
finite Coxeter fan.  For dominant $\nu$, set
\[
 K_\nu=\Pi_\nu+R,\qquad
 G_R(\nu;X)=\sum_{x\in K_\nu\cap(\nu+Q^\vee)}X^x.
\]
The monomials may be taken in the group algebra of $P^\vee$.
Denote the fundamental weights, dual to the simple coroots, by
$\omega_i$.  The complete support description of $K_\nu$ is
\begin{equation}
 \langle x,w\omega_i\rangle
 \le\langle\nu,\omega_i\rangle+h_R(w\omega_i)
       \qquad(w\in W,\ i\in[n]).
 \label{geom:support-inequalities}
\end{equation}
Indeed, both summands have support functions linear on every
Coxeter cone.  Every functional is a nonnegative combination of
the fundamental-weight rays of one such cone, so these inequalities
imply all support inequalities.

If $\lambda-d^\vee$ and $\lambda-e^\vee$ are dominant, taking minima
of the right-hand sides of \eqref{geom:support-inequalities} yields
\begin{equation}
 K_{\lambda-d^\vee}\cap K_{\lambda-e^\vee}
       =K_{\lambda-(\max(d,e))^\vee}.
 \label{geom:polytope-intersection}
\end{equation}
The parameter on the right is dominant by the last argument of
Lemma~\ref{geom:cover-data}.  In particular all lower polytopes are
contained in $K_\lambda$, and inclusion--exclusion gives the
generating function of the boundary layer as
\begin{equation}
 \partial G_R(\lambda;X)
 =\sum_{E\subseteq\mathcal D(\lambda)}(-1)^{|E|}
                    G_R(\lambda-\beta_E;X).
 \label{geom:boundary-operator}
\end{equation}
The decrement in this formula is a componentwise maximum, rather
than the sum of the cover vectors.

\subsection{Brion cancellation and exposed Levi faces}

For $w\in W$, let $r_R(w)$ be the support vertex of $R$ on the
interior of the support chamber $wC^+$.  We identify vector and
functional spaces by a $W$-invariant inner product; the Coxeter
chambers in the two spaces have the same root hyperplanes.
The refined form of Brion's theorem~\cite{brion} is
\begin{equation}
 G_R(\nu;X)
   =\sum_{w\in W}
       \frac{X^{w\nu+r_R(w)}}
            {\prod_{i=1}^n(1-X^{-w\alpha_i^\vee})}.
 \label{geom:refined-brion}
\end{equation}
Here and below an equality of rational functions represents a
finite generating polynomial.  When $\nu$ is regular, the normal fan
of $K_\nu$ is precisely the Coxeter fan, and this is the usual vertex
formula: its tangent cones have primitive generators
$-w\alpha_i^\vee$, a lattice basis.  At a wall, the same identity
follows by refining each normal cone by the Coxeter fan.  Under
polar-cone valuation, the subdivision-boundary terms have polars
containing lines and hence zero rational generating function.
Repeated support vertices consequently combine to their ordinary
Brion contribution.  This argument also applies to a
lower-dimensional polytope; it does not assert a disjoint subdivision
of its tangent cones.

The high-coordinate part of the boundary operator is
\[
 \partial_HG_R(\lambda;X)
 =\sum_{E\subseteq H}(-1)^{|E|}
         G_R\left(\lambda-\sum_{i\in E}\alpha_i^\vee;X\right).
\]
All displayed parameters are dominant: each selected coordinate
decreases by at most $2$, and every off-diagonal contribution
increases a Dynkin coordinate.  By
\eqref{geom:polytope-intersection}, this is exactly the generating
function of
\begin{equation}
 \left(K_\lambda\setminus
       \bigcup_{i\in H}K_{\lambda-\alpha_i^\vee}\right)
                         \cap(\lambda+Q^\vee).
 \label{geom:high-boundary}
\end{equation}
In each summand of \eqref{geom:refined-brion}, inclusion--exclusion
multiplies the numerator by
$\prod_{i\in H}(1-X^{-w\alpha_i^\vee})$.  These factors cancel,
leaving
\begin{equation}
 \partial_HG_R(\lambda;X)
   =\sum_{w\in W}
      \frac{X^{w\lambda+r_R(w)}}
           {\prod_{j\in J}(1-X^{-w\alpha_j^\vee})}.
 \label{geom:cancelled-brion}
\end{equation}

To interpret this expression, put
\[
 N_J=\left\{\eta:
       \langle\alpha_j^\vee,\eta\rangle=0\ (j\in J),\quad
       \langle\alpha_i^\vee,\eta\rangle>0\ (i\in H)\right\}.
\]
For $vW_J\in W/W_J$, choose $\eta\in N_J$.  If $H$ is empty,
$N_J=\{0\}$ and there is only one coset.  For any dominant $\nu$
whose coordinates indexed by $H$ are positive, the face of $K_\nu$
exposed by $v\eta$ is
\begin{equation}
 F_v(\nu;R)
   =\operatorname{Conv}\{vs\nu+r_R(vs):s\in W_J\}.
 \label{geom:levi-face}
\end{equation}
To see this, the chambers containing $v\eta$ in their closures are
exactly $vsC^+$, $s\in W_J$.  The exposed faces of the two Minkowski
summands are obtained from these support vertices, and their sum is
the displayed face.  Its directions lie in
$v(Q_J^\vee\otimes\mathbb R)$.  With
$p=v\nu+r_R(v)$, its affine lattice is
\begin{equation}
 (p+v(Q_J^\vee\otimes\mathbb R))\cap(\nu+Q^\vee)
          =p+vQ_J^\vee.
 \label{geom:face-lattice}
\end{equation}
Indeed, $p\equiv\nu\pmod{Q^\vee}$ and
$Q^\vee\cap(Q_J^\vee\otimes\mathbb R)=Q_J^\vee$, since a subset
of the simple-coroot basis generates a saturated sublattice.

Group \eqref{geom:cancelled-brion} by right cosets $vW_J$.
The sum over $s\in W_J$ is precisely the refined Brion formula for
$F_v(\lambda;R)$ in the lattice \eqref{geom:face-lattice}.
The remaining denominator consists of the primitive parabolic
simple-coroot directions.  Thus
\begin{equation}
 \partial_HG_R(\lambda;X)
   =\sum_{vW_J\in W/W_J}
       \sum_{x\in F_v(\lambda;R)\cap(\lambda+Q^\vee)}X^x.
 \label{geom:high-face-generating-function}
\end{equation}
The same normal-cone refinement covers degeneracies inside $J$.

\subsection{An actual disjoint partition}

\begin{theorem}[Levi-face boundary blocks]
\label{geom:levi-partition}
For each $vW_J\in W/W_J$, define
\begin{equation}
 B_v(\lambda;R)=
 \left(F_v(\lambda;R)\setminus
       \bigcup_{d\in\mathcal D_J}F_v(\lambda-d^\vee;R)\right)
                  \cap(\lambda+Q^\vee).
 \label{geom:block-definition}
\end{equation}
Then the full boundary layer has the disjoint decomposition
\begin{equation}
 \left(K_\lambda\setminus
       \bigcup_{d\in\mathcal D(\lambda)}K_{\lambda-d^\vee}\right)
                   \cap(\lambda+Q^\vee)
       =\bigsqcup_{vW_J\in W/W_J}B_v(\lambda;R).
 \label{geom:full-partition}
\end{equation}
Empty unions and empty blocks are allowed.
\end{theorem}
\begin{proof}
The left side of \eqref{geom:high-face-generating-function} is the
generating function of the set \eqref{geom:high-boundary}, with
coefficients $0$ or $1$.  Every coefficient on its right side is a
sum of nonnegative integers.  Equality therefore proves that the
lattice sets of the exposed faces are pairwise disjoint and exhaust
the high boundary.  This is a set identity, obtained before any
specialization of $X$.

For $d\in\mathcal D_J$, the decrement $d^\vee$ pairs to zero with
$\eta\in N_J$.  Consequently $K_{\lambda-d^\vee}$ and
$K_\lambda$ have the same support value at $v\eta$.  Their containment
and the definition of an exposed face give
\[
 K_{\lambda-d^\vee}\cap F_v(\lambda;R)
                  =F_v(\lambda-d^\vee;R).
\]
The high coordinates of $\lambda-d^\vee$ remain at least $2$, so
these are the faces described in \eqref{geom:levi-face}.
Removing the remaining lower polytopes from the disjoint high
boundary proves \eqref{geom:full-partition}.
\end{proof}

For completeness, the full inclusion--exclusion cancellation can
also be written
\begin{equation}
 \partial G_R(\lambda;X)
 =\sum_{w\in W}\sum_{E\subseteq\mathcal D_J}(-1)^{|E|}
   \frac{X^{w(\lambda-\beta_E)+r_R(w)}}
        {\prod_{j\in J}(1-X^{-w\alpha_j^\vee})}.
 \label{geom:full-cancelled-brion}
\end{equation}
In the cover numerator this is the factorization
\[
 \prod_{i\in H}(1-x_i)
       \sum_{E\subseteq\mathcal D_J}(-1)^{|E|}x^{\beta_E},
 \qquad x^{\sum d_i\alpha_i^\vee}=\prod_i x_i^{d_i}.
\]
Grouping by $W_J$ gives a signed sum of Levi-face generating
polynomials.  Theorem~\ref{geom:levi-partition} supplies the stronger
description by disjoint differences of faces.

\subsection{Translations within a zone}

Figure~\ref{fig:levi-boundary} illustrates the set-theoretic content
of Theorem~\ref{geom:levi-partition}. It is the lattice boundary
layer, rather than the entire continuous difference of polytopes,
that decomposes into the indicated face lattices.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,scale=.83]
  \path[fill=PBblue!6,draw=PBblue!65,line width=.85pt]
    (-1,{2*sqrt(3)}) -- (-2.5,{1.5*sqrt(3)}) --
    (-2.5,{-1.5*sqrt(3)}) -- (-1,{-2*sqrt(3)}) --
    (3.5,{-sqrt(3)/2}) -- (3.5,{sqrt(3)/2}) -- cycle;
  \path[fill=PBgray!20,draw=PBgray!70,line width=.8pt]
    (.5,{1.5*sqrt(3)}) -- (-2.5,{sqrt(3)/2}) --
    (-2.5,{-sqrt(3)/2}) -- (.5,{-1.5*sqrt(3)}) --
    (2,{-sqrt(3)}) -- (2,{sqrt(3)}) -- cycle;
  \foreach \i in {-4,-3,-2,-1,0} {
    \foreach \j in {-4,-3,-2,-1,0} {
      \pgfmathtruncatemacro{\pbvalid}{(\i-\j>=-1)&&(\i-\j<=3)}
      \ifnum\pbvalid=1
        \fill[PBgray!75]
          ({-1+1.5*(\i-\j)},{2*sqrt(3)+sqrt(3)/2*(\i+\j)})
          circle[radius=1.55pt];
      \fi
    }
  }
  \draw[PBteal,line width=2.3pt]
    (-1,{2*sqrt(3)}) -- (-2.5,{1.5*sqrt(3)});
  \draw[PBorange,line width=2.3pt]
    (3.5,{sqrt(3)/2}) -- (3.5,{-sqrt(3)/2});
  \draw[PBviolet,line width=2.3pt]
    (-2.5,{-1.5*sqrt(3)}) -- (-1,{-2*sqrt(3)});
  \foreach \p in {(-1,{2*sqrt(3)}),(-2.5,{1.5*sqrt(3)})}
    \fill[PBteal!85!black] \p circle[radius=2.3pt];
  \foreach \p in {(3.5,{sqrt(3)/2}),(3.5,{-sqrt(3)/2})}
    \fill[PBorange!85!black] \p circle[radius=2.3pt];
  \foreach \p in {(-2.5,{-1.5*sqrt(3)}),(-1,{-2*sqrt(3)})}
    \fill[PBviolet!85!black] \p circle[radius=2.3pt];
  \draw[PBteal!70,line width=.45pt]
    (-2.85,3.1) -- (-2.0,{5*sqrt(3)/3});
  \node[anchor=east,text=PBteal!80!black,inner sep=2pt]
    at (-2.9,3.1) {$F_{\{1\}}(\lambda)$};
  \draw[PBorange!80,line width=.45pt] (3.62,0) -- (3.98,0);
  \node[anchor=west,text=PBorange!85!black,inner sep=2pt]
    at (4,0) {$s_2F_{\{1\}}(\lambda)$};
  \draw[PBviolet!75,line width=.45pt]
    (-2.85,-3.1) -- (-2.0,{-5*sqrt(3)/3});
  \node[anchor=east,text=PBviolet!85!black,inner sep=2pt]
    at (-2.9,-3.1) {$s_1s_2F_{\{1\}}(\lambda)$};
  \node[above,inner sep=4pt] at (-1,{2*sqrt(3)}) {$\lambda$};
  \node[above right,inner sep=3pt] at (.5,{1.5*sqrt(3)}) {$\mu$};
  \node[text=PBblue!80!black] at (2.75,2.6) {$\Pi_\lambda$};
  \node[fill=white,fill opacity=.85,text opacity=1,inner sep=2.5pt]
    at (-.05,.2) {$\Pi_\mu$};
  \node at (.5,4.75)
    {$\lambda=\omega_1^\vee+3\omega_2^\vee,\qquad H=\{2\},\quad J=\{1\}$};
  \node at (.5,-4.25)
    {$\mu=\lambda-\alpha_2^\vee=2\omega_1^\vee+\omega_2^\vee$};
  \node at (.5,-4.85)
    {$\bigl|(\Pi_\lambda\setminus\Pi_\mu)\cap(\lambda+Q^\vee)\bigr|=18-12=6$};
\end{tikzpicture}
\caption{An exact Levi boundary layer in type $A_2$, with
$R=\{0\}$ and $\lambda=(1,3)$. The sole lower cover is
$\mu=\lambda-\alpha_2^\vee=(2,1)$. Removing the gray inner
polytope removes 12 of the 18 points of the target lattice coset.
The six surviving points lie on the three highlighted edges
indexed by $W/W_{\{1\}}$. Each edge has two lattice points.
The continuous two-dimensional regions between the polygons contain
no additional points of this coset; the assertion is about lattice
sets, not equality of those continuous regions with the edges.}
\label{fig:levi-boundary}
\end{figure}

\begin{theorem}[Translation of each Levi block]
\label{geom:block-translation}
If $z(\lambda)=z(\mu)$ and $\delta=\mu-\lambda$, then
\begin{equation}
 B_v(\mu;R)=v\delta+B_v(\lambda;R)
                         \qquad(vW_J\in W/W_J).
 \label{geom:block-translation-equation}
\end{equation}
This equality holds across different cosets of $Q^\vee$ in $P^\vee$.
\end{theorem}
\begin{proof}
The coordinates of $\delta$ indexed by $J$ vanish, so $W_J$ fixes
$\delta$.  The cover list $\mathcal D_J$ is the same at both
parameters.  Formula \eqref{geom:levi-face} gives, for $d=0$ and
for every $d\in\mathcal D_J$,
\[
 F_v(\mu-d^\vee;R)
       =v\delta+F_v(\lambda-d^\vee;R).
\]
Moreover $v\delta-\delta\in Q^\vee$: each simple reflection changes
an integral coweight by an integral multiple of a simple coroot.
Translation by $v\delta$ therefore carries $\lambda+Q^\vee$ to
$\mu+Q^\vee$.  Taking the face differences proves the claim.
The vector $v\delta$ is independent of the representative of $vW_J$.
\end{proof}

Apply this construction with
\begin{equation}
 R_q=R_b-q^{-1}R_A\qquad(q\in W).
 \label{geom:boat-deformation}
\end{equation}
By Theorem~\ref{cnt:coxeter-fan}, these are lattice polytopes with
normal fans coarsened by the Coxeter fan.  The exact slice formula,
Theorem~\ref{cnt:slice-saturation}, identifies the interval's $q$
slice with $K_\lambda\cap(\lambda+Q^\vee)$ and associates to a label
$\nu$ the geometric alcove $q(\nu+A^-)$.  All lower-cover parameters
lie in the same lattice coset, so subtracting their interval slices
gives exactly the boundary layer in
Theorem~\ref{geom:levi-partition}.

\begin{corollary}[Levi blocks of a paper boat]
\label{geom:boat-blocks}
The actual alcoves of $\operatorname{PB}_{A,b}(\lambda)$ have a
disjoint partition indexed by $(q,vW_J)\in W\times W/W_J$:
\begin{equation}
 \mathcal B_{q,v}(\lambda)
     =\{q(\nu+A^-):\nu\in B_v(\lambda;R_q)\}.
 \label{geom:alcove-block}
\end{equation}
If $z(\lambda)=z(\mu)$, the corresponding block is translated by
\begin{equation}
 \mathcal B_{q,v}(\mu)
      =qv(\mu-\lambda)+\mathcal B_{q,v}(\lambda).
 \label{geom:alcove-block-translation}
\end{equation}
In particular, the boat cardinality is constant on each of the
at most $3^n$ zones, for every fixed $A,b\in\mathcal F$ and every
fixed length-zero conjugation.
\end{corollary}
\begin{proof}
The partition and translation follow from the slice interpretation
and Theorem~\ref{geom:block-translation}.  The length-zero correction
used to represent a coweight translation stabilizes $A^-$ and hence
does not alter this geometric alcove.  A change of coweight coset
therefore causes no exception.  Finally, a fixed conjugation
preserves the relevant sets and their cardinalities.
\end{proof}

The indexing in \eqref{geom:alcove-block} is not a partition into
physical Weyl chambers.  A physical chamber section may contain
several blocks.  The next section proves that all blocks contributing
to that section have the same translation vector.
\FloatBarrier

\section{Translations in physical Weyl chambers}
\label{ch:section}
\label{sec:chamber-translations}

We now pass from the Levi blocks to sections by the finite Weyl
chambers through the origin.  The additional ingredient is a root
bound for the support vertices of a translation polytope.  It gives
a strict inequality at the threshold $m_i=2$, which is needed to
control actual open alcoves.

\subsection{A root bound from Bruhat order}

\begin{lemma}[Extremal translation labels]
\label{ch:root-bound}
For $a\in W_{\mathrm{aff}}$, let $r_a(w)$ be the support vertex of
$R_a$ on the interior of $wC^+$.  For every $\beta\in\Phi^+$,
\begin{equation}
 \langle r_a(w),w\beta\rangle\ge
 \begin{cases}
 0,&w\beta\in\Phi^+,\\
 -1,&w\beta\in-\Phi^+.
 \end{cases}
 \label{ch:root-bound-equation}
\end{equation}
The assertion does not require $a$ to be a fundamental factor.
\end{lemma}
\begin{proof}
Inverting an element $t_\xi v$ gives
$(t_\xi v)^{-1}(0)=-v^{-1}\xi$.  Inversion preserves Bruhat order,
so the definition of $R_a$ is equivalently
\begin{equation}
 R_a=-\operatorname{Conv}\{y(0):y\le a^{-1}\}.
 \label{ch:inverse-orbit-polytope}
\end{equation}
The support vertex is well-defined by
Theorem~\ref{cnt:coxeter-fan}.  Choose $y\le a^{-1}$ with
$\xi=y(0)=-r_a(w)$, and put $\alpha=w\beta$.  If $z$ is a
functional in the interior of $wC^+$, then
$\langle\alpha^\vee,z\rangle>0$.

Suppose $\alpha>0$ and
$\langle r_a(w),\alpha\rangle<0$.  Integrality gives
$\langle\xi,\alpha\rangle\ge1$.  Write $yA^-=\xi+vA^-$.
Every finite root has values strictly between $-1$ and $1$ on
$vA^-$, so $\langle x,\alpha\rangle>0$ throughout $yA^-$.
The wall $\langle x,\alpha\rangle=0$ separates $A^-$ from $yA^-$.
Reflection $s$ in a separating wall is a Bruhat descent on the left:
the corresponding positive affine root becomes negative under
$y^{-1}$, whence $sy<y$.  Thus $sy\le a^{-1}$.  However,
\[
 -sy(0)=r_a(w)+\langle\xi,\alpha\rangle\alpha^\vee
\]
has a strictly larger value at $z$, contradicting the support property.

If $\alpha<0$ and
$\langle r_a(w),\alpha\rangle<-1$, then
$\langle\xi,\alpha\rangle\ge2$.  This time the separating wall is
$\langle x,\alpha\rangle=1$: the root has values in $(0,1)$ on
$A^-$ and values strictly above $1$ on $yA^-$.  Its reflection is
again a Bruhat descent, but
\[
 -sy(0)=r_a(w)+
       (\langle\xi,\alpha\rangle-1)\alpha^\vee
\]
strictly increases the support value.  This proves both cases.
\end{proof}

We will also need the exact effect of a length-zero element on root
coordinates.  The sign convention here is determined by the negative
base alcove.

\begin{lemma}[The integral shift of a length-zero element]
\label{ch:omega-shift}
If $\sigma=t_\eta u\in\Omega$, so $\sigma A^-=A^-$, then for every
$\alpha\in\Phi$,
\begin{equation}
 \langle\eta,u\alpha\rangle
       =\mathbf1_{\{\alpha>0\}}-\mathbf1_{\{u\alpha>0\}}.
 \label{ch:omega-shift-equation}
\end{equation}
\end{lemma}
\begin{proof}
The identity $\sigma A^-=A^-$ gives an equality of open intervals
\[
 \langle\eta,u\alpha\rangle+\langle A^-,\alpha\rangle
                              =\langle A^-,u\alpha\rangle.
\]
For a positive root the interval is contained in $(-1,0)$, and for
a negative root in $(0,1)$.  The shift is an integer because
$\eta\in P^\vee$.  It must therefore be $0$ when the signs agree,
$1$ when $\alpha>0>u\alpha$, and $-1$ in the opposite case.
\end{proof}

\subsection{Localizing a Levi block in physical chambers}

Continue to use the sets $H,J$ associated to a zone.  Define
\begin{equation}
 \mathcal C_J=\{x:\langle x,\beta\rangle>0
                  \text{ for every }\beta\in\Phi^+\setminus\Phi_J^+\}.
 \label{ch:parabolic-cone}
\end{equation}
This is a convex open cone; it is all of the ambient space if
$J=[n]$.  The subgroup $W_J$ permutes
$\Phi^+\setminus\Phi_J^+$.  A regular point of $\mathcal C_J$ lies in one of
the chambers $sC^+$, $s\in W_J$, and all these chambers lie in $\mathcal C_J$.
Indeed, one may move the point to the dominant chamber for the
subsystem $\Phi_J$; the inequalities for the other positive roots
are unchanged.  Together these are the inequalities for $C^+$.

\begin{proposition}[The chamber support of a block]
\label{ch:block-localization}
Fix $A,b\in\mathcal F$ and $\sigma=t_\eta u\in\Omega$.  The image
under $\sigma$ of the block $\mathcal B_{q,v}(\lambda)$ from
\eqref{geom:alcove-block} is contained in $uqv\mathcal C_J$.  In particular,
each of its alcoves lies in a physical chamber $hC^+$ with
$h\in uqvW_J$.
\end{proposition}
\begin{proof}
The support vertex of $R_q=R_b-q^{-1}R_A$ on the chamber $tC^+$ is
\[
 c_q(t)=r_b(t)-q^{-1}r_A(qtw_0).
\]
Here $-qtC^+=qtw_0C^+$, which explains the occurrence of $w_0$;
no assumption that $w_0=-1$ is made.  By
\eqref{geom:levi-face}, the corresponding Levi face has vertices
among
\begin{equation}
 x_t=t\lambda+r_b(t)-q^{-1}r_A(qtw_0),
                                  \qquad t\in vW_J.
 \label{ch:face-vertices}
\end{equation}

Fix $a\in A^-$ and $\beta\in\Phi^+$.  Lemma~\ref{ch:root-bound}
and the strict root inequalities for $A^-$ imply
\begin{equation}
 \langle r_b(t),t\beta\rangle+\langle a,t\beta\rangle>-1.
 \label{ch:first-strict-bound}
\end{equation}
If $t\beta>0$, the first term is nonnegative and the second is in
$(-1,0)$; if $t\beta<0$, the first is at least $-1$ and the second
is in $(0,1)$.  Apply the same lemma to the support chamber
$qtw_0C^+$ and the positive root $-w_0\beta$.  It gives the sharper
second-factor bound
\begin{equation}
 \langle r_A(qtw_0),-qt\beta\rangle
                  \ge-\mathbf1_{\{qt\beta>0\}}.
 \label{ch:second-bound}
\end{equation}
Using Lemma~\ref{ch:omega-shift} with $\alpha=qt\beta$, we obtain
\begin{align}
 \langle\sigma q(x_t+a),uqt\beta\rangle
 &=\langle\lambda,\beta\rangle
   +\langle r_b(t),t\beta\rangle
   +\langle a,t\beta\rangle
   +\langle r_A(qtw_0),-qt\beta\rangle
   +\langle\eta,uqt\beta\rangle\notag\\
 &>\langle\lambda,\beta\rangle-1
                         -\mathbf1_{\{uqt\beta>0\}}\notag\\
 &\ge\langle\lambda,\beta\rangle-2.
 \label{ch:strict-root-inequality}
\end{align}
Thus the integral shift of $\sigma$ cancels the intermediate sign
in \eqref{ch:second-bound}.

Every positive root outside $\Phi_J$ has a positive coefficient on
some simple root indexed by $H$.  Its pairing with $\lambda$ is
therefore at least $2$.  Inequality
\eqref{ch:strict-root-inequality} is consequently strictly positive,
including when this pairing is exactly $2$.

Write $t=vs$, $s\in W_J$.  For
$\beta_0\in\Phi^+\setminus\Phi_J^+$, apply the preceding inequality
to $s^{-1}\beta_0$, which is still positive and outside $\Phi_J$.
It says
\[
 \langle\sigma q(x_t+a),uqv\beta_0\rangle>0.
\]
Convexity extends these inequalities from the vertices $x_t$ to
the whole face in \eqref{geom:levi-face}, for every $a\in A^-$.
They therefore hold on every alcove of the block.  The description
of regular points of $\mathcal C_J$ gives the asserted physical chambers.
\end{proof}

For a set of group elements, we regard its associated alcoves as a
collection of open subsets of the ambient vector space.  Let
\begin{equation}
 \mathcal P_{A,b,\sigma}(\lambda;h)
 =\{\sigma\mathcal A_x:x\in\operatorname{PB}_{A,b}(\lambda),\
                            \sigma\mathcal A_x\subset hC^+\}.
 \label{ch:section-definition}
\end{equation}
Since $\sigma A^-=A^-$, these are also the alcoves indexed by
$\sigma x\sigma^{-1}$.  The chamber in this definition passes
through the original origin, even when $\sigma$ is not linear.

\begin{theorem}[Translation of every physical chamber section]
\label{ch:physical-translation}
Let $A,b\in\mathcal F$, $\sigma\in\Omega$, and $h\in W$ be fixed.
If $z(\lambda)=z(\mu)$ and $\delta=\mu-\lambda$, then
\begin{equation}
 \mathcal P_{A,b,\sigma}(\mu;h)
        =h\delta+\mathcal P_{A,b,\sigma}(\lambda;h).
 \label{ch:physical-translation-equation}
\end{equation}
The parameters need not lie in the same coroot-lattice coset.
\end{theorem}
\begin{proof}
By Corollary~\ref{geom:boat-blocks}, the block indexed by $(q,vW_J)$
is translated by $qv\delta$.  After applying $\sigma=t_\eta u$, its
translation vector is $uqv\delta$.  Proposition~\ref{ch:block-localization}
places both the source and target blocks in $uqv\mathcal C_J$.
For every internal root $\gamma\in\Phi_J$,
\[
 \langle uqv\delta,uqv\gamma\rangle
                    =\langle\delta,\gamma\rangle=0,
\]
because $W_J$ fixes $\delta$.  Translation consequently preserves
all internal root signs.  Both endpoints have the same strictly
positive external root signs, by their membership in $uqv\mathcal C_J$.
The exact physical chamber of an alcove is therefore preserved.

If that chamber is $hC^+=uqvsC^+$ with $s\in W_J$, then
$h\delta=uqvs\delta=uqv\delta$.  Thus every block contributing
to the fixed section is translated by the same vector $h\delta$.
Taking their disjoint union proves the equality.  The lattice
transport in Theorem~\ref{geom:block-translation} includes different
coweight cosets, so no additional restriction is needed.
\end{proof}

\subsection{The interior model and the first boundary layer}

Figure~\ref{fig:chamber-translation} shows the preceding theorem
on actual alcoves, including a change of coweight coset.
\begin{figure}[htbp]
\centering
\input{figures/a2_chamber_translation}
\caption{Physical chamber translations in type $A_2$ for
$A=b=e$, $\sigma=e$, $\lambda=(2,2)$, and $\mu=(3,2)$.
The two boats have 36 alcoves each, with six in each fixed chamber.
Colors identify the same physical chambers in the two panels.
In the right panel the dashed outlines mark the old positions;
the arrows are $h\delta$, where $\delta=\omega_1^\vee$.
The six chamber sections move by their respective vectors, while
the origin and its chamber walls stay fixed.
The parameters belong to different coroot-lattice cosets.}
\label{fig:chamber-translation}
\end{figure}

\begin{theorem}[A $W\times W$ model in the interior]
\label{ch:interior-model}
Suppose $\langle\lambda,\alpha_i\rangle\ge2$ for every $i$.
Set
\[
 c_q(w)=r_b(w)-q^{-1}r_A(qww_0).
\]
The entire paper boat consists of the pairwise distinct alcoves
\begin{equation}
 \left\{q\bigl(w\lambda+c_q(w)+A^-\bigr):
                                      (q,w)\in W\times W\right\}.
 \label{ch:interior-alcoves}
\end{equation}
Consequently
\begin{equation}
 |\operatorname{PB}_{A,b}(\lambda)|=|W|^2.
 \label{ch:interior-cardinality}
\end{equation}
For every fixed $\sigma\in\Omega$, each physical chamber section
of its image contains exactly $|W|$ alcoves.
\end{theorem}
\begin{proof}
Now $J=\varnothing$.  The faces in
Theorem~\ref{geom:levi-partition} are vertices, and there are no
remaining low-coordinate covers.  In the $q$ slice, the vertex on
$wC^+$ is $w\lambda+c_q(w)$, proving exhaustion in
\eqref{ch:interior-alcoves}.  The normal fan of the regular orbit
polytope $\Pi_\lambda$ is exactly the Coxeter fan.  The normal fan
of a Minkowski sum is the common refinement of the two normal fans;
adding $R_q$ therefore does not identify these $|W|$ vertices.
Different $q$ slices represent different affine elements and hence
different alcoves.  This proves pairwise distinctness and the count.

If $\sigma=t_\eta u$, Proposition~\ref{ch:block-localization} places
the singleton block $(q,w)$ in $uqwC^+$, since $\mathcal C_\varnothing=C^+$.
For each $h$, the equation $h=uqw$ has exactly one solution $w$ for
each $q$.  There are therefore $|W|$ alcoves in that physical chamber.
\end{proof}

The next formula describes a boundary layer with precisely one
coordinate below the interior threshold.  For a lattice polytope
$R$ with Coxeter-coarsened normal fan, define nonnegative integral
edge lengths by
\begin{equation}
 r_R(w)-r_R(ws_j)=\ell_R(w,j)\,w\alpha_j^\vee,
 \qquad
 E_j(R)=\sum_{wW_{\{j\}}\in W/W_{\{j\}}}\ell_R(w,j).
 \label{ch:edge-sums}
\end{equation}
Adjacent support vertices differ in the displayed root direction;
convexity gives the nonnegative sign.  The coefficient is integral
because $w\alpha_j^\vee$ is primitive in $Q^\vee$.  It is the same
for the two representatives $w$ and $ws_j$, and can be zero.
Write $E_j(a)=E_j(R_a)$ and let $j\mapsto j^*$ be opposition,
defined by $w_0\alpha_j=-\alpha_{j^*}$.

\begin{proposition}[One low Dynkin coordinate]
\label{ch:first-boundary}
If $\langle\lambda,\alpha_j\rangle=k\in\{0,1\}$ and all other
Dynkin coordinates are at least $2$, then
\begin{equation}
 |\operatorname{PB}_{A,b}(\lambda)|
    =\frac{|W|^2}{2}(k+1)
          +|W|\bigl(E_j(b)+E_{j^*}(A)\bigr).
 \label{ch:first-boundary-equation}
\end{equation}
The same count holds after any fixed length-zero conjugation.
\end{proposition}
\begin{proof}
Here $J=\{j\}$.  A nonzero decrement supported on $J$ is
$d\alpha_j^\vee$, with $d\ge1$, and would require $2d\le k$.
Hence $\mathcal D_J$ is empty.  Each Levi block in a $q$ slice is
a lattice segment, possibly a point.  The corresponding orbit
segment has lattice length $k$ in the primitive direction
$w\alpha_j^\vee$.  Adding the face of $R_q$ gives length
$k+\ell_{R_q}(w,j)$, and thus
$k+\ell_{R_q}(w,j)+1$ lattice points.  Summing over the $|W|/2$
two-element cosets gives the slice cardinality
\begin{equation}
 \frac{|W|}{2}(k+1)+E_j(R_q).
 \label{ch:first-boundary-slice}
\end{equation}

Support vertices add under Minkowski sum, so the edge sums are
additive.  They are invariant under $R\mapsto vR$ for $v\in W$,
by reindexing $w\mapsto v^{-1}w$.  Negation satisfies
\[
 r_{-R}(w)=-r_R(ww_0),\qquad E_j(-R)=E_{j^*}(R):
\]
indeed $ws_jw_0=ww_0s_{j^*}$ and
$w_0\alpha_{j^*}^\vee=-\alpha_j^\vee$, so
$\ell_{-R}(w,j)=\ell_R(ww_0,j^*)$.
Consequently
\[
 E_j(R_b-q^{-1}R_A)=E_j(b)+E_{j^*}(A),
\]
independently of $q$.  Sum \eqref{ch:first-boundary-slice} over $q$
to obtain \eqref{ch:first-boundary-equation}.  Conjugation preserves
cardinality.
\end{proof}

In particular, changing the sole low coordinate from $0$ to $1$
changes the boat cardinality by $|W|^2/2$, independently of $A,b$.
The edge sums can also be recovered from folded support vertices:
if $\gamma_a(w)=w^{-1}r_a(w)$, then
\begin{equation}
 2E_j(a)=\left\langle\sum_{w\in W}\gamma_a(w),\alpha_j\right\rangle.
 \label{ch:folded-edge-sum}
\end{equation}
Indeed, applying $w^{-1}$ to the first identity in
\eqref{ch:edge-sums} and summing over $w$ gives
\[
 (1-s_j)\sum_w\gamma_a(w)
       =\sum_w\ell_a(w,j)\alpha_j^\vee
       =2E_j(a)\alpha_j^\vee.
\]
The reflection formula proves \eqref{ch:folded-edge-sum}.

\subsection{Why the whole boat need not translate}

Physical chamber translations do not combine into one translation
of the entire boat.  A simple family already shows the obstruction.
Take $A=b=e$, $\lambda=2\rho^\vee$ and $\mu=3\rho^\vee$, where
$\rho^\vee=\sum_i\omega_i^\vee$.  Since $R_e=\{0\}$, the interior
model is
\[
 \{q(w\nu+A^-):q,w\in W\},\qquad \nu\in\{\lambda,\mu\}.
\]
These finite collections are $W$-stable.  Their average alcove
barycentres are therefore $W$-fixed and hence zero, since the roots
span the ambient space.  A translation between the collections
would have to be the zero vector.  On the other hand,
\[
 \operatorname{Conv}\!\left(\bigcup_{q,w}q(w\nu+\overline{A^-})\right)
   =\Pi_\nu+\operatorname{Conv}\!\left(\bigcup_q q\overline{A^-}\right).
\]
Its support value in a strictly dominant direction increases from
$\lambda$ to $\mu$, because the first summand increases by
$h_{\Pi_{\rho^\vee}}$.  The two convex hulls differ, so the zero
translation is impossible.  Thus the distinct chamber vectors in
Theorem~\ref{ch:physical-translation} are necessary even in this
basic example.

\section{The prescribed face-volume formula}
\label{geo:section}
\label{sec:geometric-counting}

The leading term in Theorem~\ref{cnt:polynomial} has an immediate
volume interpretation. We now give such an interpretation for
\emph{every} degree. The relevant volumes are those of the standard
parabolic faces of the original orbit polytope. The fixed
deformations $H_q$ affect their coefficients, but do not change the
family of volume functions.

\subsection{Face volumes and their normalization}

For $J\subseteq[n]$, put
\begin{equation}\label{geo:face-definitions}
 L_J=\bigoplus_{j\in J}\mathbb Z\alpha_j^\vee,
 \qquad F_J(\lambda)=\operatorname{Conv}(W_J\lambda),
 \qquad U_J(\lambda)=\operatorname{Vol}_{L_J}(F_J(\lambda)).
\end{equation}
The volume is taken in the affine space $\lambda+(L_J)_{\mathbb R}$
with its fixed dimension $|J|$. It is ordinary Lebesgue measure
divided by the covolume of $L_J$, without a factorial. We set
$U_\varnothing=1$. In particular, a nonempty face whose dimension
drops at a singular parameter has zero $|J|$-dimensional volume;
one does not replace this by its lower-dimensional intrinsic volume.
If $V_J$ denotes Euclidean $|J|$-dimensional volume and
$c_J=\operatorname{covol}(L_J)$, then
\begin{equation}\label{geo:euclidean-conversion}
                   V_J=c_JU_J,\qquad c_\varnothing=1.
\end{equation}
These are precisely the standard faces used in
\cite[Definition~4.7]{boat}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
  \begin{scope}[scale=.66]
    \path[fill=PBblue!7,draw=PBblue!65,line width=.85pt]
      (0,{2*sqrt(3)}) -- (-3,{sqrt(3)}) -- (-3,{-sqrt(3)}) --
      (0,{-2*sqrt(3)}) -- (3,{-sqrt(3)}) -- (3,{sqrt(3)}) -- cycle;
    \path[fill=PBteal,fill opacity=.09]
      (0,0) -- (60:4.55) arc[start angle=60,end angle=120,radius=4.55] -- cycle;
    \draw[->,PBgray!80,densely dashed,line width=.55pt]
      (0,0) -- (60:4.65) node[above right,inner sep=1pt] {$\omega_1^\vee$};
    \draw[->,PBgray!80,densely dashed,line width=.55pt]
      (0,0) -- (120:4.65) node[above left,inner sep=1pt] {$\omega_2^\vee$};
    \draw[->,PBgray!80,line width=.55pt]
      (0,0) -- (1.8,{.6*sqrt(3)})
      node[right,inner sep=2pt] {$\alpha_1^\vee$};
    \draw[->,PBgray!80,line width=.55pt]
      (0,0) -- (-1.8,{.6*sqrt(3)})
      node[left,inner sep=2pt] {$\alpha_2^\vee$};
    \node[text=PBteal!80!black,fill=white,fill opacity=.85,text opacity=1,
      inner sep=1.5pt] at (0,2.1) {$C^+$};
    \node at (0,-1.25) {$F_{\{1,2\}}(\lambda)=\Pi_\lambda$};
    \fill[PBgray] (0,0) circle[radius=1.15pt];
    \node[below,inner sep=3pt] at (0,0) {$0$};
    \draw[PBteal,line width=2.15pt]
      (-3,{sqrt(3)}) -- (0,{2*sqrt(3)});
    \draw[PBorange,line width=2.15pt]
      (0,{2*sqrt(3)}) -- (3,{sqrt(3)});
    \node[text=PBteal!80!black,fill=white,inner sep=1.5pt]
      at (-2.15,3.17) {$F_{\{1\}}(\lambda)$};
    \node[text=PBorange!85!black,fill=white,inner sep=1.5pt]
      at (2.15,3.17) {$F_{\{2\}}(\lambda)$};
    \fill[PBred] (0,{2*sqrt(3)}) circle[radius=2.2pt];
    \draw[PBred!70,line width=.45pt]
      (0,{2*sqrt(3)+.13}) -- (0,4.05);
    \node[fill=white,inner sep=1.5pt] at (0,4.43)
      {$F_\varnothing(\lambda)=\{\lambda\}$};
    \node at (0,5.45) {$\lambda=2\omega_1^\vee+2\omega_2^\vee$};
  \end{scope}
  \begin{scope}[shift={(6.4,0)},scale=.66]
    \path[fill=PBblue!5]
      (0,{2*sqrt(3)}) -- (-3,{sqrt(3)}) -- (-3,{-sqrt(3)}) --
      (0,{-2*sqrt(3)}) -- (3,{-sqrt(3)}) -- (3,{sqrt(3)}) -- cycle;
    \begin{scope}
      \clip (0,{2*sqrt(3)}) -- (-3,{sqrt(3)}) -- (-3,{-sqrt(3)}) --
        (0,{-2*sqrt(3)}) -- (3,{-sqrt(3)}) -- (3,{sqrt(3)}) -- cycle;
      \foreach \k in {-2,-1,0,1,2} {
        \draw[PBgray!22,line width=.3pt]
          ({1.5*(-5-\k)},{sqrt(3)/2*(-5+\k)}) --
          ({1.5*(5-\k)},{sqrt(3)/2*(5+\k)});
        \draw[PBgray!22,line width=.3pt]
          ({1.5*(\k+5)},{sqrt(3)/2*(\k-5)}) --
          ({1.5*(\k-5)},{sqrt(3)/2*(\k+5)});
        \draw[PBgray!22,line width=.3pt] ({1.5*\k},-5) -- ({1.5*\k},5);
      }
    \end{scope}
    \draw[PBblue!70,line width=.85pt]
      (0,{2*sqrt(3)}) -- (-3,{sqrt(3)}) -- (-3,{-sqrt(3)}) --
      (0,{-2*sqrt(3)}) -- (3,{-sqrt(3)}) -- (3,{sqrt(3)}) -- cycle;
    \foreach \a in {-2,-1,0,1,2} {
      \foreach \b in {-2,-1,0,1,2} {
        \pgfmathtruncatemacro{\pbvalid}{abs(\a-\b)<=2}
        \ifnum\pbvalid=1
          \fill[PBblue!85!black]
            ({1.5*(\a-\b)},{sqrt(3)/2*(\a+\b)}) circle[radius=1.65pt];
        \fi
      }
    }
    \fill[PBred] (0,{2*sqrt(3)}) circle[radius=2.2pt];
    \node[above,inner sep=3pt] at (0,{2*sqrt(3)}) {$\lambda$};
    \node[below right,inner sep=3pt] at (0,0) {$0$};
    \node at (0,5.45) {$S_\lambda=\Pi_\lambda\cap(\lambda+Q^\vee)$};
    \node at (0,-4.45) {$\lambda+Q^\vee=Q^\vee,\qquad |S_\lambda|=19$};
  \end{scope}
\end{tikzpicture}
\caption{The prescribed faces and a saturated lattice slice for
type $A_2$ at $\lambda=(2,2)$. Left: the point $F_\varnothing$,
the two standard parabolic edges $F_{\{1\}}$ and $F_{\{2\}}$,
and the full polygon $F_{\{1,2\}}$. The pale sector is $C^+$;
arrows indicate root and coweight directions. Right: the 19 points
of $S_\lambda=\Pi_\lambda\cap Q^\vee$. For $A=b=e$ every
$q$-slice has this lattice set, so the interval has $6\cdot19=114$
elements. The volume formula uses the geometric objects on the
left to count the lattice points on the right and their fixed
deformations.}
\label{fig:parabolic-faces}
\end{figure}

\begin{lemma}[Independence of the prescribed volume functions]
\label{geo:independence}
Each $U_J$ is a homogeneous polynomial of degree $|J|$ in
$m_j$, $j\in J$. Its squarefree coefficient
\begin{equation}\label{geo:diagonal-coefficient}
       d_J=\left[\prod_{j\in J}m_j\right]U_J
\end{equation}
is strictly positive, with $d_\varnothing=1$. The $2^n$ polynomials
$U_J$ are linearly independent.
\end{lemma}
\begin{proof}
The coweights $\omega_i^\vee$ with $i\notin J$ are fixed by $W_J$.
They contribute only a translation to $F_J(\lambda)$. The parabolic
version of the support-function argument in
\eqref{cnt:minkowski-orbit} gives
\begin{equation}\label{geo:parabolic-minkowski}
 F_J(\lambda)-\lambda
       =\sum_{j\in J}m_jK_{J,j},\qquad
 K_{J,j}=\operatorname{Conv}(W_J\omega_j^\vee)-\omega_j^\vee.
\end{equation}
Volume of a Minkowski sum is a homogeneous polynomial of the ambient
dimension, which proves the first assertion, also on the boundary.

For $j\in J$, the polytope $K_{J,j}$ contains the segment
$[0,-\alpha_j^\vee]$, since
$s_j\omega_j^\vee=\omega_j^\vee-\alpha_j^\vee$. These segments
are independent and form a unit parallelepiped in the lattice $L_J$.
By multilinearity and monotonicity of mixed volume, the coefficient
of $\prod_{j\in J}m_j$ in \eqref{geo:parabolic-minkowski} is at
least the corresponding coefficient for the sum of these segments,
which is $1$. In particular $d_J>0$.

Suppose $\sum_I a_IU_I=0$. The coefficient of
$\prod_{j\in J}m_j$ can receive a contribution only from terms
with $|I|=|J|$, by homogeneity. Since $U_I$ depends only on the
variables indexed by $I$, a contribution also requires $J\subseteq I$,
and hence $I=J$. That coefficient is $a_Jd_J$, so every $a_J$ is
zero. This proves independence.
\end{proof}

\subsection{A fixed deformation on the Coxeter fan}

\begin{theorem}[Fixed-deformation formula]\label{geo:fixed-deformation}
Let $H$ be any $M$-lattice polytope whose normal fan is refined by
the Coxeter fan $\Sigma$, where $M=Q^\vee$. There are unique rational
numbers $\gamma_{J,H}$, independent of $\lambda$, such that
\begin{equation}\label{geo:fixed-deformation-equation}
 \#((B_\lambda+H)\cap M)
        =\sum_{J\subseteq[n]}\gamma_{J,H}U_J(\lambda)
 \qquad(m_i\in\mathbb Z_{\geq0}).
\end{equation}
\end{theorem}
\begin{proof}
We give the toric argument, including the lattice identification that
determines the volume normalization. Set
$N=\operatorname{Hom}(M,\mathbb Z)$ and let $X=X_\Sigma$.
Write $\omega_1,\ldots,\omega_n\in N$ for the fundamental
\emph{weights}, dual to the simple coroot basis of $M$. The rays
of a chamber of $\Sigma$ are generated by this lattice basis, and
the same is true after applying $W$. Thus $X$ is smooth. It is
projective because $\Sigma$ is the normal fan of the lattice polytope
$\Pi_{\rho^\vee}-\rho^\vee$, where
$\rho^\vee=\sum_i\omega_i^\vee$ is regular. These statements use
the coroot lattice in the polytope space and its dual \emph{weight}
lattice in the fan space.

Let $D_i$ and $D_H$ be the torus-invariant nef Cartier divisors
associated to $Q_i$ and $H$. They exist because their integral support
functions are linear on $\Sigma$. Put $D_\lambda=\sum_i m_iD_i$.
The divisor $D_\lambda+D_H$ corresponds to $B_\lambda+H$ and is
nef for every $m_i\geq0$. The toric description of global sections
and Demazure vanishing identify its lattice-point count with its
Euler characteristic. Hirzebruch--Riemann--Roch therefore gives
\begin{equation}\label{geo:riemann-roch}
 \#((B_\lambda+H)\cap M)
  =\deg\left(e^{D_\lambda}e^{D_H}
                      \operatorname{Td}(X)\cap[X]\right).
\end{equation}
The vanishing and Riemann--Roch statements are given in
\cite[Theorem~9.2.3 and equation~(13.0.1)]{cox}; the fixed-fan formulation
also appears in \cite[Section~5, equation~(5.2)]{fultonsturmfels}.
Exponentials are finite in the Chow ring, truncated above degree $n$.

The class to expand is the \emph{fixed} class
\[
            \mathcal T_H=e^{D_H}\operatorname{Td}(X)\cap[X].
\]
The Chow groups of a complete toric variety are generated by its
orbit closures \cite[Proposition~1.1]{fultonsturmfels}. Thus, degree
by degree, choose rational coefficients $a_{\sigma,H}$ such that
\begin{equation}\label{geo:fixed-todd-expansion}
          \mathcal T_H=\sum_{\sigma\in\Sigma}
                                      a_{\sigma,H}[V(\sigma)].
\end{equation}
This expansion need not be unique, but it is chosen once for $H$;
none of its coefficients involves $\lambda$.

For $k=\dim V(\sigma)=n-\dim\sigma$, the intersection--volume
formula for a nef toric divisor is
\begin{equation}\label{geo:intersection-volume}
 \deg\left(\frac{D_\lambda^k}{k!}\cap[V(\sigma)]\right)
 =\operatorname{Vol}_{M\cap\sigma^\perp}
                         (\operatorname{face}_\sigma(B_\lambda)).
\end{equation}
See \cite[Theorem~13.4.3]{cox}. In this formula the division by $k!$
converts the intersection number into our ordinary lattice volume;
the ``normalized volume'' in that reference includes this factorial.
The formula applies to nef restrictions even when their polytopes
are lower dimensional, in which case both sides vanish for $k>0$.

We now identify these faces, rather than leaving them as unspecified
faces of a deformed polytope. Use minimum normal cones for the toric
polytope convention. The cone
\[
            \sigma_J=\operatorname{cone}(-\omega_i:i\notin J)
\]
selects $F_J(\lambda)-\lambda$. Every cone of $\Sigma$ is
$w\sigma_J$ for a unique set of types $J$ and a suitable $w\in W$.
Its selected face of $B_\lambda$ is therefore
\[
                     wF_J(\lambda)-\lambda.
\]
For regular $\lambda$, this is the usual parabolic-face description
of a Weyl orbit polytope. It remains true on a wall: faces commute
with Minkowski addition, and one may apply the regular assertion to
$\lambda+\epsilon\rho^\vee$ and let $\epsilon$ decrease to zero.
The use of minimum cones fixes the sign convention in this face
identification.

The direction lattice of this face is exactly
\begin{equation}\label{geo:face-lattice}
 M\cap(w\sigma_J)^\perp=wL_J.
\end{equation}
Indeed the equations $\langle x,\omega_i\rangle=0$, $i\notin J$,
set the corresponding simple-coroot coordinates to zero. A subset
of a lattice basis spans a saturated sublattice. A Weyl element
preserves $M$ and normalized volume. The right side of
\eqref{geo:intersection-volume} is consequently $U_J(\lambda)$.
Only the degree-$k$ term of $e^{D_\lambda}$ contributes on
$V(\sigma)$. Substituting \eqref{geo:fixed-todd-expansion} into
\eqref{geo:riemann-roch} and grouping by $J$ proves existence in
\eqref{geo:fixed-deformation-equation}, with
\[
 \gamma_{J,H}=\sum_{\sigma\text{ of type }J}a_{\sigma,H}\in\mathbb Q.
\]
All the toric statements used above hold for nef divisors, so this
proof already includes every wall and the origin. Alternatively,
multivariate Ehrhart polynomiality and
\eqref{geo:parabolic-minkowski} extend the identity from strictly
positive integral parameters to the whole orthant.

Finally Lemma~\ref{geo:independence} proves uniqueness. It also shows
that the nonuniqueness of the intermediate Chow expansion does not
affect the grouped coefficients $\gamma_{J,H}$.
\end{proof}

The expansion of $\mathcal T_H$, rather than an expansion of a class
depending on $D_\lambda+D_H$, is the step that fixes the desired
family of faces. The volumes on the right of
\eqref{geo:fixed-deformation-equation} belong to $\Pi_\lambda$,
although the lattice points on the left belong to $B_\lambda+H$.

\subsection{The geometric counting theorem}

\begin{theorem}[Prescribed geometric formula]\label{geo:main}
For every reduced crystallographic root system and every fixed
$A,b\in\mathcal F$, there are unique rational numbers
$\nu_{J,A,b}$ and unique real numbers $\mu_{J,A,b}$ such that
\begin{equation}\label{geo:main-equation}
 |J_{A,b}^{\tau}(\lambda)|
    =\sum_{J\subseteq[n]}\nu_{J,A,b}U_J(\lambda)
    =\sum_{J\subseteq[n]}\mu_{J,A,b}V_J(\lambda)
\end{equation}
for every dominant integral $\lambda$ and every $\tau\in\Omega$.
The coefficients are independent of $\lambda$, its coweight coset,
and $\tau$, and satisfy
\begin{equation}\label{geo:coefficient-normalization}
 \mu_{J,A,b}=\frac{\nu_{J,A,b}}{c_J},\qquad
                         \nu_{[n],A,b}=|W|.
\end{equation}
\end{theorem}
\begin{proof}
The slice formula \eqref{cnt:counting-formula} expresses the interval
count as a sum over the fixed $M$-lattice polytopes
$H_q=R_b+(-q^{-1}R_A)$. Their normal fans are refined by $\Sigma$,
by Theorem~\ref{cnt:coxeter-fan}. Apply
Theorem~\ref{geo:fixed-deformation} to each of them and set
\[
                 \nu_{J,A,b}=\sum_{q\in W}\gamma_{J,H_q}.
\]
Equation \eqref{geo:euclidean-conversion} gives the Euclidean
coefficients. Independence of the $U_J$ proves uniqueness in both
normalizations. Length-zero conjugation preserves interval counts,
so the same coefficients apply to every $\tau$. There is only one
prescribed volume of degree $n$, namely $U_{[n]}$. Comparison with
\eqref{cnt:leading-term} gives $\nu_{[n],A,b}=|W|$.
\end{proof}

This is the formula in \cite[Conjecture~4.10]{boat}; its one-factor
specialization $A=e$ gives the geometric polynomial of
\cite[Conjecture~1.3]{boat}. In particular, the conclusion concerns
all lower-degree terms, in addition to the common highest-degree
term. No positivity assertion for the coefficients is needed.

The uniqueness argument also gives a direct algebraic extraction
rule. With $P_{A,b}$ from Theorem~\ref{cnt:polynomial},
\begin{equation}\label{geo:extraction-rule}
 \boxed{\displaystyle
 \nu_{J,A,b}
   =\frac{[\prod_{j\in J}m_j]P_{A,b}(m)}{d_J}.}
\end{equation}
For $J=\varnothing$, this says
$\nu_{\varnothing,A,b}=P_{A,b}(0)=|J_{A,b}(0)|$.
For a nonempty $J$, the denominator is a positive rational number
depending only on the parabolic root system and the fixed volume
normalization. Thus the formula determines all geometric coefficients
from the interval polynomial without choosing explicit local Todd
coefficients or a preferred representative of the Todd cycle.

\section{Examples and further consequences}\label{sec:examples}

\subsection{A complete rank-one example}

Take $\Phi=A_1$ and use the coordinate
$x=\langle\alpha,v\rangle$ on the apartment. Then
$A^-=(-1,0)$, $Q^\vee=2\mathbb Z\omega^\vee$,
$W=\{1,s\}$, and $\mathcal F=\{e\}$. Put
$\lambda=m\omega^\vee$, where $m\ge0$. The endpoint alcove is
$(m,m+1)$ and the endpoint has length $m+1$.
In the infinite dihedral group a reduced word is alternating. The
subwords of an alternating word of length $\ell\ge1$ contain
both alternating words of each length $1,\ldots,\ell-1$ and just
one of length $\ell$. Thus the interval has $2\ell$ elements.
In alcove coordinates this says
\begin{equation}\label{ex:rankone-interval}
 \mathcal J(m)=\{(k,k+1):-m-1\le k\le m\},
 \qquad |\mathcal J(m)|=2m+2.
\end{equation}
The same-coset lower parameter is $m-2$. Consequently
\[
 \mathcal B(0)=\{(-1,0),(0,1)\},
 \qquad \mathcal B(1)=\mathcal J(1),
\]
and, for $m\ge2$,
\begin{equation}\label{ex:rankone-boat}
 \mathcal B(m)=
 \{(-m-1,-m),(-m,-m+1),(m-1,m),(m,m+1)\}.
\end{equation}
For $m,m'\ge2$, the two positive alcoves translate by $m'-m$ and the two
negative alcoves by its negative. This is the physical chamber theorem, including
the case of opposite parity parameters. It also gives the interior
size $4=|W|^2$ directly.

The Weyl polytope is $[-m\omega^\vee,m\omega^\vee]$.
Its length in units of the lattice $Q^\vee$ is $m$, so
\[
 U_\varnothing=1,\qquad U_{\{1\}}=m,
 \qquad P_{e,e}(m)=2U_\varnothing+2U_{\{1\}}.
\]
This example distinguishes the interval polynomial, which grows,
from the interior boat size, which is constant. It also shows why
the coweight coset must be retained when taking lower parameters.

\subsection{Opposition and interchange of the factors}

The slice description records a useful symmetry without requiring
an interchange of the factors in the group word.
\begin{proposition}\label{ex:opposition}
Let $\lambda^*=-w_0\lambda$. Then
\[
 P_{A,b}(\lambda)=P_{b,A}(\lambda^*).
\]
If $w_0=-1$, the two factors may be interchanged with $\lambda$
unchanged.
\end{proposition}
\begin{proof}
Apply $-q$ to the lattice slice
$(\Pi_\lambda+R_b-q^{-1}R_A)\cap(\lambda+Q^\vee)$.
Its image is
\[
 (\Pi_{\lambda^*}+R_A-qR_b)\cap(\lambda^*+Q^\vee),
\]
because $q\lambda\equiv\lambda\pmod{Q^\vee}$,
$\lambda^*\equiv-\lambda\pmod{Q^\vee}$, and
$-\Pi_\lambda=\Pi_{\lambda^*}$. This is the slice with index
$q^{-1}$ for the pair $(b,A)$. Summing over $q$ proves the claim.
\end{proof}

\subsection{An explicit type-\texorpdfstring{$B_3$}{B3} volume formula}

The next example illustrates the coefficient extraction in
Section~\ref{sec:geometric-counting}. Its numerical coefficients
were obtained by exact computation, with independent interval checks
described in Appendix~\ref{app:verification}; the general existence
and uniqueness theorem is independent of this example.

Use simple roots $e_1-e_2,e_2-e_3,e_3$ and write
\[
 \lambda=(p+q+r,q+r,r),\qquad p,q,r\in\mathbb Z_{\ge0}.
\]
Here $|W|=48$ and
$Q^\vee=\{(x_1,x_2,x_3)\in\mathbb Z^3:x_1+x_2+x_3
\text{ is even}\}$ has covolume $2$. For the factors $A=b=s_0$,
the exact face-volume expression is
\begin{align}\label{ex:b3-formula}
 P_{s_0,s_0}={}&184+352U_1+544U_2+544U_3\notag\\
 &+384U_{12}+864U_{13}+336U_{23}+48U_{123}.
\end{align}
Subscripts denote subsets. The normalized face volumes are
\begin{align*}
 U_1&=p,& U_2&=q,& U_3&=r,\\
 U_{12}&=\tfrac12(p^2+4pq+q^2),&
 U_{13}&=pr,& U_{23}&=q^2+4qr+2r^2,
\end{align*}
and
\begin{align*}
 U_{123}={}&\tfrac23p^3+4p^2q+6p^2r+8pq^2+24pqr+12pr^2\\
 &+\tfrac{10}{3}q^3+12q^2r+12qr^2+4r^3.
\end{align*}
For example, the coefficient of $pq$ in $P$ is $768$, while its
coefficient in $U_{12}$ is $2$; this recovers $\nu_{12}=384$.
The coefficient of $pqr$ gives $1152/24=48$, as required for
the top-volume coefficient. Specializing to the first coweight ray gives
\[
 P_{s_0,s_0}(m,0,0)=32m^3+192m^2+352m+184.
\]
At $(p,q,r)=(0,0,0),(1,1,1),(2,0,1)$ the interval cardinalities
are, respectively, $184$, $10120$, and $7352$.

\subsection{Scope of the conclusions}

The basic-factor hypothesis $A,b\in\mathcal F$ is part of the
statements. The root-edge and extremal-root arguments apply more
broadly, but the interval parametrization and the saturated-slice
formula used here rely on this hypothesis. The translation theorem
concerns open alcoves in the Weyl chambers through the origin.
Its translation depends on the chamber, and it permits parameters
from different coweight cosets. The counting theorem uses ordinary
lattice-normalized face volumes of a fixed dimension, so a degenerate
face contributes zero in that dimension. None of these conventions
can be dropped when applying the formulas.

\appendix
\section{Exact computational checks}\label{app:verification}

This appendix records auxiliary checks retained with the research
materials. They are computations with exact integers or rational
numbers. They are not proof-assistant formalizations, and they do
not replace the arguments in the main text.

\subsection{Counting and face volumes}

The parabolic-face volume polynomials were constructed using an exact
vertex formula of Lawrence~\cite{lawrence}. Two generic auxiliary
linear forms gave the same volume polynomial. For each fundamental
factor pair, squarefree coefficient extraction then determined the
candidate constants $\nu_J$. Substitution into the whole polynomial,
not only its squarefree part, gave zero residual in every coefficient.
The recorded totals are as follows.
\begin{center}
\begin{tabular}{lrr}
\toprule
Root system & Factor pairs & Coefficient comparisons\\
\midrule
$B_3$ & 576 & 11520\\
$B_4$ & 36864 & 2580480\\
$C_3$ & 576 & 11520\\
$D_4$ & 2304 & 161280\\
\midrule
Total & 40320 & 2764800\\
\bottomrule
\end{tabular}
\end{center}
These comparisons reused existing exact interval coefficient tables;
they are independent checks of the new face-volume construction, not
millions of new Bruhat-interval enumerations. As a separate check,
two implementations of reduced-subword enumeration recomputed six
complete $B_3$ intervals. Their sizes were
$184$, $10120$, $7352$, $960$, $5784$, and $7392$, in agreement with
the volume formulas. The first three are the examples in
Section~\ref{sec:examples}.

\subsection{Chamber translations}

The extremal-root inequality was checked for every fundamental factor
and every finite Weyl direction in $B_3$ and $B_4$, for a total of
$1190016$ root pairings. Twenty comparisons of same-zone parameter
pairs gave $960$ physical-chamber equalities before, and $960$ after,
a nontrivial length-zero conjugation. Twelve comparisons crossed
coweight cosets. All equalities were tested on actual alcove sets;
they were not inferred from equal cardinalities.

\subsection{Evidence files and reproducibility}

The type-$A_2$ illustrations were also checked on exact coordinates.
Reduced-subword enumeration verifies the 366-element interval and
its 13-boat tiling in Figure~\ref{fig:dominant-tiling}.
An independent alcove implementation verifies the intervals of sizes
114 and 162 in Figure~\ref{fig:chamber-translation}, subtracts their
lower intervals, and compares the resulting triangles under each
of the six chamber translations. Both boats have 36 alcoves.
The face diagrams use exact orbit vertices and lattice-coset tests;
their point counts are 19 for Figure~\ref{fig:parabolic-faces} and
$18-12=6$ for Figure~\ref{fig:levi-boundary}.
Editable TikZ sources are included under \path{figures/}.
The two subword-check programs and their records are included under
\path{anc/figures/data/}. These checks certify
the displayed examples and are separate from the general proofs.

The accompanying source package includes the small exact certificates
listed below under \texttt{anc/evidence/}. Larger historical coefficient
tables and the original enumeration programs remain in the project
research archive. The certificates record input provenance, including
source hashes where available. They describe the finite tests that
were performed; an assertion about a complete family in arbitrary
rank rests on the proofs in this article.
\begin{itemize}
\item The \texttt{B3}, \texttt{C3}, and \texttt{D4}
\path{<type>_face_volume_certificate.json} files and the
\texttt{B4} certificate record volume normalization, coefficient
extraction, and complete residual checks. For \texttt{B4},
\path{B4_face_volume_manifest.json} lists the two parts of the
coefficient table. Run \path{rebuild_B4_face_volume_certificate.py}
with an output filename to reconstruct the original JSON.
\item \texttt{independent\_interval\_audit.json}: the six separately
enumerated intervals and comparison results.
\item \texttt{physical\_chamber\_audit.json}: root inequalities and
the actual chamber-section comparisons.
\end{itemize}

\end{document}